\documentclass[a4paper,11pt]{article}

\newcommand{\AuthorName}{Hraboczki Márton}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=27mm,right=27mm,top=26mm,bottom=26mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{hyperref}
\definecolor{ink}{HTML}{173950}
\definecolor{accent}{HTML}{07685D}

\hypersetup{colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black,
pdftitle={Checking infinite descent and bounding Büchi counterexamples},pdfauthor={\AuthorName}}

\makeatletter
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\quad}
\makeatother
\setlist{leftmargin=*,itemsep=2pt,parsep=0pt,topsep=5pt}
\newtheoremstyle{result}{8pt}{6pt}{\itshape}{}{\bfseries}{}{.65em}{}
\newtheoremstyle{note}{8pt}{6pt}{}{}{\bfseries}{}{.65em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{note}

\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}

\newcommand{\SC}{\mathsf{SC}}

\newcommand{\ps}{\mathsf{PSPACE}}

\newcommand{\urlref}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern1pt #1}}
\allowdisplaybreaks
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\im}{\operatorname{im}}

\begin{document}

\thispagestyle{plain}
\begin{center}
\vspace*{-3pt}
{\fontsize{17}{19.5}\selectfont\bfseries Checking infinite descent and bounding\\
B\"uchi counterexamples\par}
\vspace{10pt}
{\large\AuthorName\par}
\vspace{4pt}
{\normalsize January 1, 2027\par}
\end{center}
\vspace{1pt}
\noindent\textbf{Abstract}\par\nobreak
\smallskip
\noindent
How long can the shortest counterexample to infinite descent be?
At trace width $m$ we give a deterministic $O^*(F_m)$ search,
where $F_m$ counts total preorders on $m$ positions. Compared
with the slope-language bound of Cohen, Jabarin, Popescu and Rowe,
the coefficient of $m\log_2 m$ in the time exponent drops from
two to one. Under SETH this is optimal even for one vertex and
two matrices. For binary $q$-state B\"uchi automata the largest
minimum rejected period is $q!(1/\ln 2)^{q+o(q)}$, even with
one initial state and one accepting state in a complete automaton.
When all states are initial and every letter contains a perfect
matching, the sharp bound is $q!$, and attaining it requires
at least $(q-3)/4$ letters. For fan-in free graphs we give an
$O^*(2^m)$ decision algorithm and prove PSPACE-completeness.
We also determine the exact state cost of recognizing bad
periods over the full matrix alphabet.
\par

\bigskip
\noindent\textbf{AI disclosure}\par\nobreak
\smallskip
\noindent The proofs and the manuscript were developed using GPT-6.3. Claude was used for
critical review and local corrections.


\medskip
\begingroup\small
\makeatletter
\renewcommand{\l@section}{\@dottedtocline{1}{0em}{2.2em}}
\let\oldnumberline\numberline
\renewcommand{\numberline}[1]{\oldnumberline{#1.}}
\centerline{\textsc{Contents}}\smallskip
\@starttoc{toc}
\makeatother
\endgroup
\clearpage
\section{Introduction}

A cyclic pre-proof can pass every local check and still admit an
infinite branch on which no trace makes progress infinitely often.
A checker should be able to exhibit such a branch. It suffices to
give a path to a closed walk and repeat that walk forever. The
closed walk need not be a simple cycle, and testing just one
traversal can miss a trace that closes only after several laps.

We study how much time is needed to find this obstruction and
how long its repeated part must be. In the finite size-change
framework of Lee, Jones and Ben-Amram \cite{LJB}, a graph has
at most $m$ positions at each vertex. An edge specifies links
between positions and distinguishes strict from weak links.
A \emph{bad period} is a nonempty closed walk on which no
circular trace over any positive number of laps uses a strict
link. This finite notion also captures the asymptotic cost of
printing a rejected ultimately periodic word for a B\"uchi
automaton, even when its prefix is free.

\subsection{Results}

An edge is \emph{fan-in free} if each target has at most one
predecessor. Our general bound counts ordered partitions of the
positions. The restricted bound uses the maximum number of ways
of choosing one representative from each block of a fixed partition.

Write $N$ for the number of reachable control vertices and $n$ for
the explicit input length. The notation $O^*$ suppresses a fixed
polynomial in $n$. Write $[m]=\{1,\ldots,m\}$. Define
\[
 P(m)=\max\left\{\prod_i b_i:\ b_i\in\mathbb N_{>0},\
                                   \sum_i b_i\le m\right\},
 \qquad F_m=\#\{\text{total preorders on }[m]\}.
\]
The empty product is one, and $F_0=1$.
For $m\ge2$ an optimal product uses threes and at most two twos.
A part $b\ge5$ can be split into $3,b-3$, a four can be replaced
by two twos, and three twos are inferior to two threes.
Thus $P(m)=\Theta(3^{m/3})$ and $P(m)\le3^{m/3}$.

\begin{thm}[Width bounds]\label{thm:main}
For finite trace graphs the following deterministic search bounds
include returning a bad period on failure. The last column gives
running times excluded for decision under the strong exponential
time hypothesis \textup{(SETH)}, for each fixed $0<\varepsilon<1$.
\begin{center}
\upshape\small
\begin{tabular}{@{}llll@{}}
\toprule
Trace links & Search & Period at most & Excluded under SETH\\
\midrule
Fan-in free & $O^*(2^m)$ & $(m^2+2)N P(m)$ & $O^*(3^{(1-\varepsilon)m/3})$\\
Unrestricted & $O^*(F_m)$ & $(m^2+2)N F_m$ & $O^*(2^{(1-\varepsilon)m\log_2 m})$\\
\bottomrule
\end{tabular}
\end{center}
With one control and total backwards functions, $P(m)$ is attained
as a shortest period for every $m\ge2$. Deciding the condition is
PSPACE-complete even with two such functions.
\end{thm}

The next result measures the largest possible value of a
\emph{minimum}. For a nonuniversal automaton we minimize $|v|$
over all rejected words $uv^\omega$, allowing an arbitrary
finite prefix $u$. Merely delaying a rejection cannot give a
large value. All logarithms without subscripts are natural.

\begin{thm}[Periods on two letters]\label{thm:overview}
Let $B_m$ be the maximum finite shortest bad period on one
control and two arbitrary matrices. Let $P_q$ be the maximum
minimum rejected period among nonuniversal binary $q$-state
B\"uchi automata with a single initial state. For either
$W_j=B_j$ or $W_j=P_j$,
\[
   \log W_j
   = \log(j!) + j\log(1/\ln 2) + O(\sqrt j\log j).
\]
The automaton estimate still holds for complete automata with
one accepting state. Universality takes deterministic time
$O^*(F_q)$. Under SETH there is no deterministic
$O^*(2^{(1-\varepsilon)q\log_2 q})$ algorithm even in this
restricted class, for any fixed $0<\varepsilon<1$.
\end{thm}

The distinction between finding a period and recognizing a
given one is already visible in the leading term. A finite
automaton reading a proposed period can guess how the initial
positions are ranked but must preserve enough information to
compare them with the current ones.

\begin{thm}[One-pass recognition]\label{thm:readintro}
Let $C_m$ count the possible $m\times m$ arrays of cross
comparisons between two lists of $m$ real numbers, allowing
ties. Over the full matrix alphabet, a minimum nondeterministic
finite automaton for nonempty bad periods has $C_m+1$ states.
A minimum complete deterministic one has $3^{m^2}+1$.
Even for two letters the worst nondeterministic state count
is $2^{2m\log_2 m+O(m)}$. With two total backward maps it
is at least $72^{m/3-O(1)}$.
\end{thm}

There are two reasons to count ties. On the algorithmic side,
equal trace histories can share a predecessor class. The order
of these classes forces certain positions to persist weakly
on every possible bad walk. This lets us search a graph of
profiles in polynomial time per profile, without guessing an
additional subset of positions. On the lower-bound side,
permutations alone give $m!$. We allow ties and vary their
multiplicities while keeping selected sums fixed. This forces
the descriptions on the two sides of every cut to agree. By
choosing the sums suitably we retain all but a subexponential
factor of the $F_m$ possibilities.

Sections~\ref{sec:subset}--\ref{sec:profiles} prove the search
bounds. Section~\ref{sec:hard} gives the decision reductions and
the exact factorial result with matchings. The construction in
Sections~\ref{sec:shape}--\ref{sec:binary} removes the matching
restriction and encodes the counters over two letters.
Section~\ref{sec:buchi} proves the B\"uchi bounds. In the
all-initial matching model a binary alphabet permits at most
$5q!/6$ for $q\ge3$, and the exact maximum at three states is
three. Theorem~\ref{thm:alphabet} explains why any fixed
alphabet eventually falls short of $q!$.
Section~\ref{sec:words} gives the exact state counts and
Section~\ref{sec:exp} reports finite checks.

\subsection{Comparison with earlier work}\label{sec:related}

Cohen, Jabarin, Popescu and Rowe \cite[Fig.~3 and Theorem~4.4]{CJPR}
compare algorithms for infinite descent at vertex width $w$.
In their notation take $w=m$ and write $N$ for the vertex count.
Their slope-language automaton bound contains
$N^2m\min\{N^4,3^{2m^2}\}$ times the exponential displayed below.
The minimum is bounded by $N^4$. Thus the comparison is uniform
in the graph size when polynomial factors in the explicit input
are suppressed.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
General infinite descent & Deterministic upper bound\\
\midrule
Order-reduced transitive looping \cite{CJPR} & $O^*(3^{2m^2})$\\
Slope-language automaton \cite{CJPR} & $O^*(2^{2m\log_2(2m)})$\\
Ordered profiles (Corollary~\ref{cor:general}) & $O^*(F_m)=O^*((m/(e\ln 2))^m)$\\
\bottomrule
\end{tabular}
\end{center}

The convention on graphs does not affect the time comparison.
Retain the reachable part for a rooted question, or use a new
source with edges to all vertices to allow arbitrary starts.
Parallel edges can be subdivided separately, inserting a weak
identity on a copy of the target positions. This preserves width
and the existence of a bad period. Lengths in our bounds count
original edges. The comparison reduces the leading coefficient
of $m\log_2m$ in the published time bound. It gives no prediction
of which implementation is faster on a particular collection of proofs.

Berardi, de' Liguoro and Osorio-Valencia
\cite[p.~2, Definition~29 and Theorem~35]{BDO} discuss the
cost of testing the progress domain condition for injective
transition graphs. This question refines the connection
between cyclic proofs and termination studied by Ikebuchi
\cite{Ike}. The graphs are fan-in free in the terminology
of \cite{BL}. Proposition~\ref{prop:pdc} and
Theorem~\ref{thm:escape} give a direct single-exponential test,
without constructing a ranking function. This answers their
algorithmic question for the abstract condition. Corollary~\ref{cor:binaryspace}
gives PSPACE-completeness at the level of abstract graphs.
Realizability by the rules of an individual calculus is a
separate restriction. Nollet, Saurin and Tasson \cite{NST} prove
PSPACE-completeness for a thread criterion in circular linear
logic. Fogarty and Vardi \cite[Theorem~5.2]{FV} already obtain
a single-exponential complementation bound for reverse-deterministic
automata in their analysis of size-change termination. The
subset test here gives the explicit base two and a smaller bound
on the period that it returns.

There are two antecedents for using orders. Full elaboration of
monotonicity constraints \cite[Sections~5--6]{BA} uses total
preorders of variable values. The profile construction of
Fogarty, Kupferman, Vardi and Wilke \cite{FKVW} orders histories
in a run graph. Here the histories make the update deterministic
for each graph edge, and their ordered predecessor maps admit
a direct search for a closed walk. State bounds for B\"uchi
complementation \cite{Yan,Sch} answer a different question.
A large number of states needed to recognize the entire complement
does not force every single witness to be long. Our lower bound
must exclude short periods after \emph{every} prefix.

\subsection{Finite conventions}\label{sec:finite}

A rooted finite directed multigraph has a finite set $X_v$ of at
most $m$ positions at each control $v$. Discard vertices unreachable
from the root. A control edge $e:v\to w$ has a matrix $M_e$ on
$X_v\times X_w$ with entries $0,1,2$ for absent, weak and strict
links. We may use one sort. Several sorts are handled by prohibiting
links between different sorts. A trace selects one position per
visited vertex and follows links. It progresses on a strict link.
Products are in path order. An entry of a product is $2$ if there
exists a trace between the indicated endpoints using a strict link,
$1$ if a trace exists and all such traces are weak, and $0$ otherwise.
This gives an associative multiplication of typed matrices.

A \emph{period} is a nonempty closed control walk. It is \emph{bad}
if no positive power has a strict diagonal. The finite size-change
condition $\SC$ requires a strict diagonal in every idempotent
product of a period. As usual the two formulations are equivalent
after negating existence of a bad period. Indeed every square matrix
has an idempotent positive power by repetition of powers and a
multiple of the resulting period. All positive powers of an
idempotent are equal. Call a period good if it is not bad. We allow repeated vertices and
parallel edges. A path leading to the period costs at most
$N-1$ additional edges.

For the usual global trace interpretation, a bad period repeated
forever precludes a trace with infinitely many strict links, even
when a finite prefix of the path may be skipped. Conversely the
classical equivalence with the global criterion follows from the
size-change theorem \cite{LJB,FSY}. Our finite search does not use
the infinitary direction.

\begin{ex}
Two loops may each have a strict diagonal and have a bad product.
Take the diagonal matrices with a single strict link, at the first
and at the second position respectively, with all other entries
zero. Their product has no link. Testing only simple control cycles
would accept this example.
\end{ex}

\section{One subset per control}\label{sec:subset}

In a fan-in free graph each column has at most one nonzero entry.
Write $f_e:X_w\rightharpoonup X_v$ for the partial map from targets
to predecessors on $e:v\to w$, with weak or strict tags. Products
are compositions in the backwards reading direction. A position
in a square product lies on a circular trace over a power precisely
when it is periodic under the partial map. Thus a period is bad if
all links used by all periodic orbits are weak.

\begin{prop}[Progress domain]\label{prop:pdc}
In this class $\SC$ is equivalent to the progress domain condition
of \cite{BDO}. For every product $M$ of a period there must exist
$x,y\in\dom(M)$ with $M_{xy}=2$, where
$\dom(M)=\{i:\exists j\ M_{ij}\ne0\}$.
\end{prop}
\begin{proof}
A circular progressing trace over a power has a strict traversal
of one copy, and both endpoints have outgoing traces through a
copy. Conversely let $M$ be idempotent and $f$ its backwards map.
Then $\dom(M)=\im f$ and all elements of this image are fixed
points of $f$. A link into the indicated $y$ therefore comes from
$y$ itself, by uniqueness.
\end{proof}

\subsection{The graph and its local test}

For each $k=0,\ldots,m$ use the graph $H_k$ on pairs
$p=(v,U)$ with $U\subseteq X_v$ and $|U|=k$. Its edges follow the
backwards reading direction. Put
\[
             (w,U)\longrightarrow(v,f_e[U])
             \tag{1}\label{eq:k}
\]
over $e:v\to w$ if $f_e$ is defined, injective and weak on $U$.
The empty set is always permitted. A component means a strongly
connected component with a nonempty internal walk. A singleton
requires a self-loop.

For an internal edge $p\to q$ write $U_p,U_q$ for the indicated
subsets. An outside position $i\notin U_p$ escapes on this edge if
$f_e(i)$ is undefined or belongs to $U_q$. Otherwise it moves to
the outside position $f_e(i)$ at $q$. Mark those pairs $(p,i)$
that can escape on some finite internal path. This is ordinary
reverse reachability from the pairs with immediate escape.
Call the component successful if \emph{all} its outside pairs are
marked. This includes the case of no outside positions.

\begin{thm}[Individual escape test]\label{thm:escape}
A fan-in free graph fails $\SC$ exactly when some $H_k$ contains
a successful component. From a successful component $C$ one can
return a bad period of length at most $(m^2+2)|C|$. The total time
of decision and search is $O^*(2^m)$.
\end{thm}
\begin{proof}
Let a bad period have idempotent product, taking a power if needed.
Its partial map $f$ fixes $U=\im f$ weakly. Reading the period
backwards transports $U$ bijectively and weakly across every step,
since a loss, a collision or a strict tag could not be undone in the
composite. The resulting walk closes in $H_{|U|}$. In its component
every outside pair can travel to the base of the walk and then
follow the walk. It must escape by the end, because the whole image
of $f$ is $U$.

Conversely, start at any $p\in C$ with the entire set of positions.
Take images along internal edges, dropping undefined values. The
current set always contains the current distinguished subset. If it
has another element, follow a shortest escape path for that element.
The number of outside images strictly decreases, because every
distinguished element is transported inside and no position splits.
There are at most $m|C|$ outside pairs, so each shortest path has
length at most $m|C|$. At most $m$ such paths are required.
Return to $p$, taking a nonempty internal cycle if the walk would
otherwise be empty. This costs at most $2|C|$ more steps.
The resulting backwards composite has full image $U_p$ and acts
on it by a weak permutation. All periodic orbits are weak. Reversing
the recorded control edges gives the claimed bad period.

There are $\sum_v 2^{|X_v|}$ subset states in all, and at most
$2^m$ lifts per control edge. Construct an outside graph with at
most $m$ copies per state and per internal edge. Component searches
and reverse reachability are linear in these explicit sizes. Keep
one next-edge pointer per marked pair. They give the shortest paths
above if marked by breadth-first search. Traversing the pointers
and updating an image of at most $m$ positions takes polynomial
time per output step. This proves the running-time bound.
\end{proof}

The order of the quantifiers in this test is useful. For every
outside pair there must exist an escape path. Nothing requires
these paths to work from a common cut in parallel. The partial
function property permits concatenating them after observing the
new image. A set of still active outside positions need only be
maintained on the single output walk.

\subsection{Packing minimal images}

We now run the test in increasing order of $k$. The next lemma is
the reason this affects the return length.

\begin{lem}[Disjoint sets of linear orders]\label{lem:pack}
Suppose $k$ is the least successful rank. At any vertex $v$ at most
$P(|X_v|)$ distinct sets $U$ occur in successful components of
$H_k$, counting all such components together.
\end{lem}
\begin{proof}
For each such $U$ the construction of Theorem~\ref{thm:escape},
started at $(v,U)$, provides a closed word with image $U$ whose
restriction to $U$ is a weak permutation. Power it to make that
restriction the weak identity. Its map $r_U$ is a partial
retraction onto $U$. In particular the entire route from each
point in $U$ back to itself is weak. Only the existence of this
power is used for counting.

Give $U$ the set of linear orders on $X_v$ in which each $u\in U$
is first in the fiber $r_U^{-1}(u)$. Under the uniform distribution
on linear orders its mass is
\[
             \prod_{u\in U}\frac{1}{|r_U^{-1}(u)|}
                      \ \ge\ \frac{1}{P(|X_v|)} .
             \tag{2}\label{eq:mass}
\]
Indeed the fibers are disjoint, and the relative orders on disjoint
sets are independent. Undefined positions are unrestricted.

If an order belonged to both $U$ and $W$, every defined application
of either retraction would move a point weakly towards the beginning
of the order, strictly so unless already fixed. Any periodic point of
their composite would therefore be fixed by both maps. The periodic
set is exactly $U\cap W$, and its routes are weak. A sufficiently
large idempotent power of this product has image precisely that
intersection, since the nonperiodic points eventually disappear or
enter the fixed set. For $U\ne W$ this gives a successful rank below
$k$ by the first part of Theorem~\ref{thm:escape}, a contradiction.
The sets of orders are disjoint, proving the bound.
\end{proof}

\begin{cor}\label{cor:fanlength}
If the fan-in free test fails, the algorithm at the first successful
rank returns a bad period of length at most $(m^2+2)N P(m)$.
\end{cor}
\begin{proof}
Every vertex of the selected component gives one of the subsets
counted in Lemma~\ref{lem:pack}. Apply Theorem~\ref{thm:escape}.
\end{proof}

\section{Ordered profiles for arbitrary graphs}\label{sec:profiles}

On a fixed path we can rank all histories ending at a
position by a lexicographic comparison of their progress bits.
The best histories induce an ordered partition. We first show
why keeping only the best predecessor class is sound around a
closed walk. We then exploit the order to avoid a second search
over subsets of classes.

\subsection{The profile quotient}

Start at the root with a single tied class, or the empty order if
there are no positions. At a control edge $e:v\to w$ with an order
of source classes, choose for each target $j$ the best source class
providing a link, with earlier classes preferred. In that class
prefer a strict link over a weak one. The new classes are the equal
keys
\[
             (\text{chosen source class},\ \text{chosen tag})
\]
ordered first by source class, then with strict first. All targets
without a link form one last class with undefined predecessor.
Do not use the index of a source to break a tie in this order.

The states of the lift are reachable pairs of a vertex and its
total preorder. Its trace positions are the \emph{classes}, ordered
from best to worst. Each class has the indicated unique predecessor
class with the indicated tag, or none. Each member of a target class
with defined predecessor has an actual incoming link of this tag
from some member of the predecessor class. This is a finite
edge-labelled variant of the profile idea of \cite{FKVW}.

Across a fixed nonempty interval, a target reachable from the
beginning has a defined chain of predecessor classes. Its origin
is the best class among possible origins, and among traces from
that class it realizes the lexicographically best bit word of tags,
with strict preferred. End classes with defined chains are ordered
by these two keys, with equal keys tied, and precede every class
whose chain is undefined. This follows by induction on the interval
length. A better key on a prefix cannot be overtaken by appending
one bit. Within equal keys the new bit decides. Classes with no
defined chain so far cannot supply a better key than one with a
defined chain.

\begin{lem}[Wordwise preservation]\label{lem:closed}
For each closed walk in the lift, its class word is bad if and only
if the projected control word is bad. Consequently the original and
lifted systems satisfy $\SC$ together.
\end{lem}
\begin{proof}
A circular progressing trace of classes over a power can be followed
backwards through actual positions, one link at a time, starting
from any member of its final class. Repeat finitely many times until
a position at the period boundary repeats. This gives a progressing
circular trace of actual positions over a power.

Conversely, take a power having a strict circular trace of actual
positions at a position $j$, and power further so that the partial
backwards map $f$ on classes is idempotent. Put $J$ equal to the
class of $j$ at both ends. Then $U=f(J)$ exists, $f(U)=U$, and
$U$ is at least as good as $J$ at the start. If the class route from
$U$ to itself were entirely weak, the end class $J$ with the same
origin could not have a better bit word, since the order repeats.
Thus its word too would be all weak and the end classes would
coincide. Now the original strict trace at $j$ started in the same
class $U$, contrary to optimality of the word at $J$.
So the class route at $U$ is strict.

A bad word at any reachable original vertex can be iterated after
a path to its base until the preorder at two boundaries repeats.
The power between them is still bad, yielding a bad closed lift.
The opposite direction follows directly by projection.
\end{proof}

\subsection{Eliminating the subset factor}\label{sec:order}

The lift has at most $\sum_v F_{|X_v|}$ controls. Applying the subset
algorithm to each level of it would introduce an additional factor
up to $2^m$. We show how to avoid it. We use the following property
of the individual arrows in the \emph{backwards} graph. Write $f:p\to q$
for an arrow from the ordered set at $p$ to the ordered set at $q$.
\begin{enumerate}[label=\textup{(O\arabic*)}]
\item The domain of $f$ is an initial segment and $f$ is nondecreasing.
\item If $a$ is weak and $b>a$, then $f(b)>f(a)$ whenever $f(b)$
is defined.
\end{enumerate}
Indeed, among the children of one class, the strict child comes
first and the weak child, if present, comes last. Tied targets
have been combined. We call such a graph \emph{ordered}.

\begin{lem}[Weak fixed points]\label{lem:inflation}
In an ordered graph a bad closed walk, read backwards, has product
$f$ satisfying $f(i)\ge i$ whenever defined, with equality only on
a weak route.
\end{lem}
\begin{proof}
Both order properties persist under composition. For the second,
a route which stays weak separates its image strictly from that
of each larger point for as long as both routes exist. If $f(i)<i$,
iteration gives a decreasing sequence until a fixed point is first
reached. All smaller arguments are in the domain by the first
property. This fixed point has a larger preimage, so its route
cannot be weak by the second property. That gives a strict circular
trace. The same obstruction excludes a strict fixed point directly.
\end{proof}

A list of \emph{anchors} consists at each vertex $p$ of
$a_1(p)<\cdots<a_s(p)$, with the same $s$ at every vertex.
Each current edge must carry each anchor weakly to the corresponding
anchor. The $s+1$ gaps are the intervals of other positions before,
between and after them, possibly empty. On any edge, a point in a
gap stays in the corresponding gap, enters an anchor, or becomes
undefined. This follows by the two order properties. Once it enters
an anchor, it stays on that anchor.

Work within a cyclic strongly connected component $C$ of the
current graph. An unanchored point is \emph{persistent} if it stays
defined and outside the anchors along every finite path from its
vertex within $C$. Its complement among the unanchored points is
computed by the reverse search for escape in
Theorem~\ref{thm:escape}. Every internal arrow carries persistent
points into persistent points. Hence if one gap contains a persistent
point somewhere, it contains one at every vertex of $C$.

\begin{lem}[A forced position]\label{lem:forced}
Choose a gap with persistent points, and at each $p$ let $b(p)$
be the greatest such point in that gap. On any bad closed walk
inside $C$, every arrow $f:p\to q$ satisfies
\[
                        f(b(p))=b(q)\quad\text{weakly}.
\]
\end{lem}
\begin{proof}
On every edge $f(b(p))\le b(q)$ by persistence. Rotate the walk
to start at $q$ and denote by $g$ the path up to the displayed
arrow, possibly empty. Then $g(b(q))\le b(p)$, again by persistence.
By Lemma~\ref{lem:inflation} and monotonicity,
\[
            b(q)\le f(g(b(q)))\le f(b(p))\le b(q).
\]
The composite route is weak. If $g(b(q))<b(p)$, the weak point
$g(b(q))$ would have the same image as a larger point. This violates
\textup{(O2)}. Hence $g(b(q))=b(p)$ and the displayed arrow itself
is weak on $b(p)$.
\end{proof}

\begin{thm}[Ordered search]\label{thm:peel}
On an ordered graph with $V'$ vertices, $E'$ edges and width $m$,
a bad period can be found or its absence certified in time
$(m+1)^{O(1)}(V'+E')$ in the adjacency-list model. A returned
period has length at most $(m^2+2)V'$.
\end{thm}
\begin{proof}
Start with empty lists. Split into strongly connected components,
discarding acyclic ones. In a cyclic component compute the escape
sets. If all outside points can escape, take the image of the
whole set along successive shortest escape paths, then return to
the initial vertex. As in Theorem~\ref{thm:escape}, each chosen
path removes at least one outside image, the anchors always
survive weakly, and the length is at most $(m^2+2)|C|$. If needed
use a nonempty return. This works also for an empty position set.

Otherwise choose one gap as in Lemma~\ref{lem:forced}. Keep exactly
the edges carrying its selected points weakly to one another.
Insert these points as one new anchor and recurse on the resulting
graph. The lemma shows that no bad closed walk is lost, and edge
deletion introduces none. The lists strictly increase along any
chain of recursive calls, so there are at most $m+1$ levels.
Separate calls at one level have disjoint vertices and internal
edges. Escape is ordinary reachability on at most $m$ copies of
each vertex and edge, with the exceptional case $m=0$ handled
directly. The successful walk is constructed only once. This
proves the bounds.
\end{proof}

\begin{cor}\label{cor:general}
For arbitrary matrices there is a deterministic search in
$O^*(F_m)$ time, with returned period length at most
\[
                   (m^2+2)\sum_{v} F_{|X_v|}.                    \tag{3}
\]
\end{cor}
\begin{proof}
Build the reachable lift by sorting the keys at each step.
There is one successor per original outgoing edge at every lifted
vertex. State lookup can use a trie on the class indices. Both
these operations and arithmetic on vertex indices cost polynomial
time in the original input length. Apply Theorem~\ref{thm:peel}
and project the resulting walk using Lemma~\ref{lem:closed}.
\end{proof}

\paragraph{Example.}
At one control with classes $1,2,3$ consider the two backwards
maps $(1,2,2)$ and $(1,1,3)$. In each repeated fiber the smaller
argument is strict and the larger is weak. The singleton fibers
are weak. All points are persistent before any anchor is chosen.
The first map sends $3$ to $2$ and is removed. With $3$ anchored
the remaining map sends $2$ to $1$. Both stay in the lower gap. The
next persistent maximum in the lower gap is $2$ and this map
is removed as well. If the second map is replaced by the weak
identity, the successive anchors $3,2,1$ instead leave a bad loop.

\paragraph{Counting profiles.}
The exponential generating function of $F_m$ is
$\sum_{j\ge0}(e^z-1)^j=1/(2-e^z)$, by the decomposition
into nonempty ordered blocks. Its closest pole to the origin
is $\rho=\ln 2$. Subtracting $1/(2(\rho-z))$ leaves a function
analytic in a larger disc. Consequently
\[
                     F_m\sim \frac{m!}{2(\ln 2)^{m+1}}.           \tag{4}
\]
Thus even a factor of the form $c^m$ multiplying $m!$ matters
when comparing the search and output bounds.

\section{Counters and lower bounds}\label{sec:hard}

The first construction uses disjoint memory blocks, each storing one
digit. The second uses a linear order of the positions, storing a
permutation. The distinction between total backward functions and
the ability to add one extra comparison to a permutation accounts
for the different lengths.

\subsection{Mixed radices}

\begin{thm}\label{thm:radix}
For any radices $b_1,\ldots,b_s\ge2$ there is a one-control fan-in
free graph with $\sum_i b_i$ positions and $1+\sum_i(b_i-1)$ letters,
all total backwards, with shortest bad period $\prod_i b_i$.
\end{thm}
\begin{proof}
Work in backwards reading order, and partition the positions into the
specified digit blocks. A test and update $(a\mapsto c)$ of a block
maps every digit to $c$, weakly from $a$ and strictly from every other
digit. An untouched block uses the weak identity.

For each $i$ and $0\le a<b_i-1$ make a letter testing and resetting
all lower digits $b_j-1\mapsto0$ for $j<i$, testing and updating
$a\mapsto a+1$ at $i$, and leaving higher digits untouched.
One more letter tests all digits at their maxima and resets them to zero.

In a period, every touched block has a unique periodic trajectory.
At each test its incoming digit is the last written value in the
cyclic order of the tests. The trajectory is entirely weak exactly
when every test reads the expected value. Untouched digits may be
fixed arbitrarily. Thus a period is bad exactly when the tests
describe a consistent circular run of the counter. From each digit
tuple there is a unique legal increment, and it adds one modulo
$\prod_i b_i$. The shortest positive return has the asserted length.
\end{proof}

Taking the optimal partition gives the first lower bound on
periods in Theorem~\ref{thm:main}. For $m=6$, for example, the
two ternary blocks give a period of length nine. This example
exhibits the exponential rate. The polynomial factor cannot be
omitted in the stated upper bound by merely replacing it with one,
as the binary examples in Section~\ref{sec:exp} show.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.12cm,y=1.23cm,>=Stealth,
  digit/.style={draw=ink!75,rounded corners=2pt,minimum width=1.03cm,
    minimum height=.62cm,font=\small,fill=ink!4},
  unitstep/.style={->,ink,semithick},carry/.style={->,accent,thick}]
\foreach \row/\a/\b/\c/\k in {0/00/01/02/1,1/10/11/12/2,2/20/21/22/3}{
 \node[digit] (a\k) at (0,-\row) {$\a$};
 \node[digit] (b\k) at (1,-\row) {$\b$};
 \node[digit] (c\k) at (2,-\row) {$\c$};
 \draw[unitstep] (a\k) -- node[above,font=\scriptsize] {$x_0$} (b\k);
 \draw[unitstep] (b\k) -- node[above,font=\scriptsize] {$x_1$} (c\k);
}
\foreach \from/\dest/\idx in {1/2/0,2/3/1}{
 \draw[carry,rounded corners=3pt] (c\from.east) -- ++(.56cm,0) -- ++(0,-.50)
 -- node[pos=.5,fill=white,inner sep=.65pt,font=\scriptsize] {$y_{\idx}$} ++(-6.40cm,0)
 |- (a\dest.west);
}
\draw[carry,rounded corners=3pt] (c3.east) -- ++(1.02cm,0) -- ++(0,-.69)
 -- node[below,midway,font=\scriptsize] {wrap} ++(-7.3cm,0) |- (a1.west);
\node[right,align=left,font=\small] at (3.28,-1) {$x_i$ advances the units\\[4pt]
$y_i$ carries to the next row\\[4pt]wrap resets both digits};
\end{tikzpicture}
\caption{A period on six positions. The nodes show the two
digits, with the low digit on the right. All nine configurations
belong to one control vertex. The letters $x_i$ and $y_i$ test
the digit they increment, and a carry also tests that the units
digit is two.}
\label{fig:ternary}
\end{figure}

\subsection{A permutation clock}\label{sec:clock}

For general matrices use a weak permutation of the positions, and
allow one extra strict link on a step. An identity step with a
strict link from $i$ to $j$ tests that the token at $i$ is greater
than the token at $j$. Pure permutations exchange tokens.
All comparisons below are on different positions.

\begin{lem}[Comparisons in a period]\label{lem:compare}
For a closed word of these instructions let $g$ be its net
permutation. Repeat the word through the order of $g$, and record
on the initial tokens all comparisons tested during these repetitions.
The word is bad if and only if a strict linear order of the tokens
satisfies the recorded comparisons.
\end{lem}
\begin{proof}
In the repeated word all tokens return to their original locations
along weak links. A trace may follow a token until a comparison,
jump on its strict link and then follow the other token. Thus each
recorded comparison gives a strict edge of the product on the
original tokens. A directed cycle of comparisons gives a strict
circular trace over a power. If the comparisons are acyclic, extend
them to a linear order by repeatedly removing a source. The token
value on a trace is unchanged at weak links and decreases at strict
links. This excludes every strict circular trace over a power of
the repeated word and therefore over any power of the original
word, by passing to a common multiple.
\end{proof}

\begin{thm}\label{thm:clock}
For width $m\ge2$ there are graphs with polynomially many controls
and outdegree at most two having a bad period, every such period
of length at least $m!$. Each edge is a weak permutation or a weak
identity with one extra strict link.
\end{thm}
\begin{proof}
Build a control program with a distinguished return vertex. Between
returns it executes the usual lexicographic successor of a
permutation. A comparison branches on the two possible strict
orders of the tokens, using the corresponding two test edges.
Unroll all bounded scans. First find the greatest $i$ with the
token at $i$ smaller than its neighbour at $i+1$. If there is no
such $i$, take a distinguished wrap edge and reverse the entire
array. Otherwise find the greatest $j>i$ whose token exceeds the
one at $i$, swap these two, then reverse the suffix after $i$.
The searches use only the two indices and a direction of scan.
They require polynomially many control states, with no cycle
within a single execution between returns. A prescribed reversal
or swap is one permutation edge. An identity may be inserted to
distinguish the wrap edge.

For distinct token values the suffix after $i$ is decreasing.
The chosen $j$ gives the smallest possible increase of the pivot
and reversal gives the least remaining suffix. Hence the program
cycles through all $m!$ permutations in lexicographic order, using
the wrap edge exactly once per $m!$ executions.

Rotate any bad period to the return vertex. By
Lemma~\ref{lem:compare} the infinite repetition is an actual
execution on a fixed linear order of the tokens. If the period
has $a$ executions and $b$ wraps, repetition through the order of
its net permutation gives $a=m!b$ by counting wraps, and $b>0$.
This last count is needed because a control return by itself need
not return the tokens to their original locations. The period
therefore has at least $m!$ edges. Conversely follow all $m!$
executions from a fixed order. They return every token to its
location and respect every comparison, so the resulting period is
bad.
\end{proof}

\subsection{The exact answer with matchings}\label{sec:matching}

The polynomial control in Theorem~\ref{thm:clock} made it possible
to test just one comparison at a time. For a single control, allow
several tests on the same step. A matching below means a perfect
matching of the source and target positions, ignoring tags.

\begin{thm}[One control with matchings]\label{thm:matching}
On $m\ge1$ positions, if every letter contains a matching and
some period is bad, there is a bad period of length at most $m!$.
This is sharp with $\binom m2+1$ letters.
\end{thm}
\begin{proof}
Place a bad word around a circle, with one layer of $m$ positions
at each cut and all prescribed arrows between layers, including
the return. The finite layered graph has no directed cycle with
a strict edge. Give a vertex the largest number of strict arrows
on a finite path from it. These finite integer heights do not
increase along arrows and decrease strictly along strict arrows.

A matching makes the sum of the heights nonincreasing from layer
to layer, hence constant around the circle. Matched heights therefore
agree individually. Every vector of heights is a permutation of the
same multiset. In $m!+1$ consecutive layers some vector repeats.
Between these two cuts the heights can be reused periodically,
so the intervening nonempty word is bad.

For sharpness let a letter transport its tokens by a weak
permutation $\pi$ and test a list of inequalities $a_s>a_t$ by
adding strict links from $s$ to $\pi(t)$. The proof of
Lemma~\ref{lem:compare} applies verbatim, or one may insert
a test for each inequality immediately before the permutation.
Use one letter for each $1\le i<j\le m$, testing
\[
  a_{i+1}>\cdots>a_m,\qquad a_j>a_i,\qquad
  a_i>a_{j+1}\quad\text{if }j<m .
\]
Its permutation swaps $i,j$ and reverses the suffix after $i$.
The wrap letter tests $a_1>\cdots>a_m$ and reverses the list.
An empty chain imposes no test. Under a strict linear order of
the tokens, precisely the lexicographic successor instruction is
enabled, with the last list returning to the first. The wrap count
of Theorem~\ref{thm:clock} proves that every bad period has length
divisible by $m!$, and one complete enumeration realizes $m!$.
\end{proof}

For $m=3$ the six letters in one period are
$23,13,23,12,23,\mathrm{wrap}$. The lists at the successive
cuts are $123,132,213,231,312,321,123$.
Allowing arbitrary matrices will increase the extremal length by
an exponential factor, even if the alphabet is then restricted
to two letters.

\subsection{Decision complexity}

\begin{thm}\label{thm:space}
Deciding $\SC$ on fan-in free graphs is $\ps$-complete even
for one vertex with total backward functions.
\end{thm}
\begin{proof}
For the space upper bound guess a vertex and a nonempty walk,
maintaining its product, the current vertex and a counter up to
$N^2 3^{m^2}+1$. A shortest path to a particular product in the
product graph needs no repetition of a typed product state. Test
for an idempotent without a strict diagonal at the chosen vertex.
The guess uses polynomial space. The equalities of deterministic
and nondeterministic polynomial space and closure under complement
give the assertion.

For hardness use the nonemptiness of the intersection of a list
of complete deterministic finite automata over the same alphabet
\cite{FHW}. Assume at least one automaton and work in backwards
reading order. Use the disjoint union of their state sets and
one additional point $d$. Every ordinary letter acts by the given
transitions, weakly, and fixes $d$ strictly. A separator maps every
automaton state to its own initial state, weakly from accepting
states and strictly from rejecting states. Map $d$ weakly to the
initial state of the first automaton at the separator. There is no
edge back to $d$ from a machine state. Every function is total.

If $w$ is accepted by all machines, $w$ followed by the separator
is bad. At the cuts after separators all periodic machine
trajectories are at their initial states, and $d$ cannot be
periodic. Conversely any period without a separator has the
strict cycle at $d$. In one with a separator pick a gap between
consecutive separators, possibly empty. If the intersection is
empty, a machine rejects that gap. Its trajectory around the
period, starting immediately after a separator, is circular and
strict at the reset after that gap. This proves hardness of failure,
and the asserted completeness follows by closure under complement.
\end{proof}

Use the strong exponential time hypothesis in its standard deterministic
form \cite{IP,SETH}. For each $0<\delta<1$ some fixed clause width
admits no $O^*(2^{(1-\delta)r})$ algorithm on $r$ variables.

\begin{thm}\label{thm:seth}
The two conditional lower bounds of Theorem~\ref{thm:main} hold.
The fan-in free one applies to total backwards functions, and the
unrestricted one already holds with weak identity matrices carrying
at most one extra strict link.
\end{thm}
\begin{proof}
\emph{Ternary blocks.}
For a fixed large integer $b$ group variables in blocks of
$h=\lfloor b\log_2 3\rfloor$ bits, padding the last. Encode the
assignments of each block by distinct words of length $b$ over three
digits. Allocate three positions to each digit. Use a cycle of
controls for the clauses. At each clause choose a literal and a word
encoding an assignment to its block making the literal true.
The letter maps each digit block concerned constantly to its
chosen value, weakly at that value and strictly elsewhere. All
other digits are unchanged weakly. For fixed $b$ the edge list is
polynomial in the formula size.

The unique periodic trajectory in a touched digit block is weak
throughout if and only if all chosen values there agree. Hence a
bad period specifies consistent assignments on the blocks it touches,
and every clause has a selected true literal. Untouched blocks can
be filled arbitrarily. Conversely a satisfying assignment yields a
bad single lap. The width is $m=3b\lceil r/h\rceil$. For any fixed
$\varepsilon>0$ choose $b$ so large that
$(1-\varepsilon)b\log_2(3)/h<1$. A time bound
$O^*(3^{(1-\varepsilon)m/3})$ would now contradict the hypothesis.
Trivial formulas with an empty clause or no clauses may be decided
immediately.

\smallskip\noindent
\emph{Order digits.}
For $m$ positions the numbers
\[
           d_i=\#\{j<i:\text{token }j\text{ is smaller than token }i\},
                 \qquad 1\le i\le m,
\]
can be independently chosen in $0,\ldots,i-1$. Indeed insert token
$i$ in the growing linear order after exactly $d_i$ earlier tokens.
Let $m$ be least with $B(m)=\sum_{i=1}^m\lfloor\log_2 i\rfloor
\ge r$. Assign the variables to distinct bit positions in these
digits. Every Boolean assignment is realizable by taking unused
bits zero, since a word of $\lfloor\log_2 i\rfloor$ bits has value
at most $i-1$.

Traverse the clauses cyclically. For a chosen literal at digit $i$,
test its bit by scanning $j=1,\ldots,i-1$. Guess a comparison of
$i$ and $j$ at each step and keep the count of smaller earlier
tokens in the control. Take the corresponding identity edge with
one strict comparison. Advance to the next clause only if the
completed count has the required bit value. A wrong bit leads to
a sink with no outgoing edge. The finite scans are acyclic and of
polynomial size. Literal choices can be made with a binary tree
of identity steps. Include at least one edge per clause.
A closed walk must traverse all clauses. The permutations are
identities, so Lemma~\ref{lem:compare} identifies bad walks exactly
with comparisons consistent with one linear order. Its digit bits
satisfy all clauses. The converse follows by reading the actual
comparisons of an order realizing a satisfying assignment.

Finally
$\log_2(m!)-m\le B(m)\le\log_2(m!)$ and
$B(m)-B(m-1)\le\log_2m$. Minimality and the integral estimate for
$\log(m!)$ give $m\log_2m=r+O(m)=r+o(r)$. Thus the proposed
running time would imply a fixed improvement in the exponential
rate for all clause widths. This completes the proof.
\end{proof}

The general upper bound and the last reduction give the same leading
coefficient in the exponent. The lower bound concerns deciding
validity, independently of the size of any particular proof text.

\section{Counting through ordered partitions}\label{sec:shape}

An ordered partition carries two kinds of information. Its blocks
have an ordered list of sizes, and the positions are distributed
among those blocks. The factorial construction changes only the
distribution. To make use of both kinds of information we need
a way to change the sizes while preventing shortcuts between
different guesses for the same cut.

\subsection{A test for agreement at cuts}

Fix integers $1\le h\le L$ and $t\ge1$. Write $d=tL$ and
$r=th$. A \emph{shape} is a composition
$\alpha=(\alpha_1,\ldots,\alpha_h)$ of $L$ into positive parts.
Fix a multiset of $t$ shapes, with multiplicity $n_\alpha$ for
each shape. A list of these shapes in any order specifies a
multiplicity for each rank $1,\ldots,r$, by concatenation.
A \emph{configuration} is a surjection $A:[d]\to[r]$ with one of
these multiplicity lists. Put
\[
             D_j(A)=\{x:A(x)\le j\},\qquad D_0(A)=\varnothing .
\]
For $j=(b-1)h+a$, where $1\le b\le t$ and $1\le a\le h$,
$|D_j(A)|$ is $(b-1)L$ plus the sum of the first $a$ parts
of the $b$th shape. In particular for each fixed $a$,
\begin{equation}\tag{5}\label{eq:massshape}
                  \sum_{b=1}^t |D_{(b-1)h+a}(A)|
               \quad\text{is independent of }A .
\end{equation}

For configurations $A,B$ let $T(A,B)$ have a weak link from $x$
to $y$ when $A(x)=B(y)$ and a strict link when $A(x)>B(y)$.
There are no other links. A correct sequence of such transitions
has the same configuration on the two sides of each cut. The
following converse is the reason for keeping a multiset of shapes.

\begin{lem}[Agreement at every cut]\label{lem:agreement}
A nonempty circular list $T(A_i,B_i)$ is bad if and only if
$B_i=A_{i+1}$ at all cuts, with indices read cyclically.
\end{lem}
\begin{proof}
Agreement supplies periodic integer ranks and excludes progress.
For the converse assume the list is bad. We prove equality
of the corresponding sets $D_j$ at all cuts by induction on
the offset $a=1,\ldots,h$, simultaneously in $b$.

Fix $j=(b-1)h+a$. At every cut $i$ we have
\[
                 |D_j(B_i)|>|D_{j-1}(A_{i+1})|.
\]
For $a=1$ the right side is $(b-1)L$. For $a>1$ it equals
$|D_{j-1}(B_i)|$ by induction. Hence at every cut choose a
position $x_i$ with
\[
                      B_i(x_i)\le j\le A_{i+1}(x_i).
\]
The chosen positions form a circular trace. If at any cut
$D_j(B_i)\nsubseteq D_j(A_{i+1})$, choose $x_i$ there with
$A_{i+1}(x_i)>j$. The outgoing link is then strict, which is
impossible. Thus at every cut there is inclusion for this $j$.
Doing this for all $b$, the two sums in \eqref{eq:massshape} at
that cut are equal, so every inclusion is equality. This proves
the induction and recovers the configurations.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.76cm,y=0.64cm, every node/.style={font=\small}]
\foreach \p/\q/\a/\b in {0/1/1/1,1/2/1/2,2/3/2/2,3/4/3/3,4/5/4/4,5/6/5/4,6/7/5/5,7/8/6/6}{
 \pgfmathsetmacro{\xx}{(\p+\q)*.5}
 \fill[ink!6] (\p,1.45) rectangle (\q,2.4);
 \fill[accent!8] (\p,-.35) rectangle (\q,.6);
 \node at (\xx,1.925) {$\a$};
 \node at (\xx,.125) {$\b$};
}
\foreach \x in {0,2,3,4,5,7,8}{\draw[ink,thin] (\x,1.45)--(\x,2.4);}
\foreach \x in {0,1,3,4,6,7,8}{\draw[accent,thin] (\x,-.35)--(\x,.6);}
\draw[very thick,ink] (4,1.45)--(4,2.4);
\draw[very thick,accent] (4,-.35)--(4,.6);
\node[left] at (-.25,1.925) {$B_i$};
\node[left] at (-.25,.125) {$A_{i+1}$};
\node[right] at (8.25,1.925) {$(2,1,1)\quad(1,2,1)$};
\node[right] at (8.25,.125) {$(1,2,1)\quad(2,1,1)$};
\draw[-{Stealth},thick,accent] (1.5,1.4)--(1.5,.65);
\draw[-{Stealth},thick,accent] (5.5,1.4)--(5.5,.65);
\draw[thick,accent] (1.5,1.92) circle (.39);
\draw[thick,accent] (1.5,.12) circle (.39);
\end{tikzpicture}
\caption{Two guesses at one cut, with $L=4$, $h=3$ and $t=2$.
Each arrow identifies one position across the cut. At offset one
the two prefix sizes are $2,5$ above and $1,6$ below. Their sum
is fixed. The circled position carries the first rank into the
second, forcing a strict outgoing step in the trace for $j=1$.}
\label{fig:shape}
\end{figure}

\subsection{Agreement from both ends}\label{sec:pal}

It is sometimes cheaper to expose the ranks from both ends.
In this subsection allow any specified collection of compositions
of $d$ into $r$ parts. We call such a collection \emph{compatible}
if Lemma~\ref{lem:agreement} holds for all arrangements of its
parts, that is, for all configurations having one of these
multiplicity lists. The arrangements permute the positions of
the ranks, keeping their prescribed multiplicities.

\begin{lem}[Two ends]\label{lem:pal}
The palindromic compositions of $d$ into $r$ parts form a
compatible collection.
\end{lem}
\begin{proof}
Suppose all cuts agree on $D_{j-1}$. The argument in
Lemma~\ref{lem:agreement} gives
$D_j(B_i)\subseteq D_j(A_{i+1})$ at every cut.
The same inclusion follows if all cuts agree on $D_{j+1}$.
Indeed choose at each cut a position with
$B_i(x_i)\le j+1\le A_{i+1}(x_i)$, possible because all ranks
occur and the sets at $j+1$ agree. A point violating the desired
inclusion can be chosen there and makes the \emph{incoming} link
strict.

Start with $D_0$ and $D_r$. At stage $j$ approaching the middle,
we therefore have inclusion at both $j$ and $r-j$. For every
allowed configuration $A$,
\[
                        |D_j(A)|+|D_{r-j}(A)|=d .
\]
Both inclusions must be equalities, also when the indices
coincide. Continue to the middle.
\end{proof}

\subsection{The number of configurations}

Write $B_m$ for the largest finite shortest bad period on one
control and two arbitrary matrices of width $m$, and $U_m$ for
the same maximum allowing any finite number of matrices.

\begin{prop}\label{prop:count}
For the fixed shape multiplicities above,
\[
 U_d\ \ge\ M(\boldsymbol n):=
       \frac{t!}{\prod_\alpha n_\alpha!}\,
       \frac{d!}{\prod_\alpha(\alpha_1!\cdots\alpha_h!)^{n_\alpha}} .
\]
Moreover
\[
             F_m \exp\big(-O(\sqrt m\log m)\big)\le U_m
                       \le (m^2+2)F_m .
\]
\end{prop}
\begin{proof}
The first expression counts configurations by their shape list
and then their entries. Enumerate them in a single cycle and
use the matrices $T(A,B)$ of successive configurations as letters.
Lemma~\ref{lem:agreement} forces a complete lap in every bad word.
Distinct transitions cannot be confused since the source and
target ranks are recovered from their ordered rows and columns.

For a quantitative bound we can relax the fixed multiset. The
proof of Lemma~\ref{lem:agreement} needs only fixed block lengths,
fixed $h$ and the $h$ sums in \eqref{eq:massshape}. Let
\[
        c_{L,h}=\sum_{\alpha_1+\cdots+\alpha_h=L,\ \alpha_j\ge1}
                     \frac{1}{\alpha_1!\cdots\alpha_h!}.
\]
Since $\sum_{h=1}^L c_{L,h}=F_L/L!$, some $h$ gives
$c_{L,h}\ge F_L/(L!\,L)$. Allowing all lists gives
$d!c_{L,h}^t$ configurations. Retain the most frequent tuple
of column sums $\big(\sum_b\alpha_{b,a}\big)_{a=1}^h$, where
$\alpha_{b,a}$ is part $a$ in block $b$. There are at most
$(d+1)^h$ tuples and the sums in \eqref{eq:massshape} are then
fixed. Apply the same construction. Take $L=\lfloor\sqrt m\rfloor$,
$t=\lfloor m/L\rfloor$ and pad $d$ to $m$ with weak fixed
positions. By (4), $\log(F_L/L!)=L\log(1/\ln2)+O(1)$.
The losses in the logarithm from choosing $h$, retaining a tuple
and padding are $O(t\log L+h\log(d+1)+L\log m)$ in total.
Corollary~\ref{cor:general} gives the upper bound.
\end{proof}

The preceding alphabet has one letter per configuration. An
encoding that stored even a modest fraction of the letters in
the control would give little information about short inputs.
We next replace this enumeration by a finite program.

\subsection{Which column totals should be used?}\label{sec:choice}

In the remaining construction take $t=L=s$, so $d=s^2$.
The shapes form the rows of an $s\times h$ positive integer
matrix $C$ of row sum $s$. We keep the column totals fixed and
allow \emph{all} matrices with those margins. Lemma~\ref{lem:agreement}
continues to apply by \eqref{eq:massshape}. Let $M_s$ be the
number of configurations when $h$ maximizes $c_{s,h}$ and the
column totals are as equal as possible, in nonincreasing order.

\begin{lem}\label{lem:balanced}
These column totals maximize the number of configurations for
the chosen $h$. In particular
\[
           M_s\ge \frac{d!\,c_{s,h}^{\,s}}{(d+1)^h}
                \ge F_d\exp\big(-O(s\log(s+1))\big).
\]
\end{lem}
\begin{proof}
For each matrix $C$ the weight to be counted is
$d!/\prod_{b,a} C_{ba}!$. Keep all columns except two fixed,
including the values of their entries. In row $b$ let $w_b$ be
the sum left for the two columns. Rows with $w_b<2$ give no
contribution. Up to a common factor the counts by first column
total are the coefficients of
\[
             \prod_b \left(\sum_{j=1}^{w_b-1}
                                       \binom{w_b}{j}z^j\right).
\]
Each factor has symmetric unimodal coefficients about $w_b/2$.
Their product has the same property about $\sum_b w_b/2$.
Indeed each nonnegative symmetric unimodal sequence is a nonnegative
linear combination of indicator functions of integer intervals with
the same center. The convolution of two interval indicators is
symmetric and increases up to a possibly flat maximum. Moving a unit
from a larger total to a smaller one when they differ by at least
two therefore never decreases the count. Sum over the fixed
columns and iterate. Permutations of columns preserve the weight.
The estimates now follow from the counting argument of
Proposition~\ref{prop:count}.
\end{proof}

\subsection{A program for all the configurations}\label{sec:program}

We describe a program on $d$ data positions. It will be compiled
into two letters in Section~\ref{sec:binary}. A permutation step
carries the data by weak permutation links. A test superimposes
one link on the identity. A strict link $i\to j$ tests $a_i>a_j$,
a weak one tests $a_i\ge a_j$. Thus the outcomes of a comparison
can be made disjoint by using $a_i>a_j$ and $a_j\ge a_i$.
No tests of data are made by an external numerical oracle.

For a fixed matrix $C$ visit the arrangements of its multiset of
ranks in lexicographic order. The algorithm is as in
Theorem~\ref{thm:clock}, using the last strict ascent and the
rightmost strictly larger value. The suffix is now nonincreasing.
The pivot increases to the smallest larger available value, and
reversing the suffix leaves the least possible remainder.
If there is no ascent, reverse the array to its nondecreasing
arrangement and invoke a change of matrix, called a
\emph{switch}. Let $A(C)$ denote this nondecreasing arrangement.
The switch guesses $C$ and its cyclic successor $C'$ in row-major
lexicographic order among the prescribed matrices. It applies
exactly
\[
                       T(A(C),A(C')).
\]
There is a separate instruction for the wrap from the last matrix
to the first. After a switch the permutation algorithm resumes.
A \emph{round} is one successor computation, including a switch
if the arrangement is last for its matrix.

\begin{lem}[Faithful execution]\label{lem:run}
Every bad closed execution, returning to a round boundary, has a
positive multiple of $M_s$ rounds. There is a bad closed execution.
\end{lem}
\begin{proof}
First suppose there is no switch. Repeat the execution through
the order of its net permutation. On the initial tokens draw all
the weak and strict tests in these repetitions. There is no cycle
containing a strict test, since following tokens between successive
tests in further repetitions would give a strict circular trace.
Give the tokens heights by longest strict-path count, as in
Theorem~\ref{thm:matching}. The tests are true in this total
preorder. The arrangements would increase lexicographically
forever, which is impossible.

Now consider the permutation and test segment between the output
of one switch and the input of the next. Let $g_i$ be its weak
permutation, ignoring tests. Denote the two switches by
$T(A_i,B_i)$ and $T(A_{i+1},B_{i+1})$. Include the case of an
empty segment. Deleting the test links preserves badness,
and composing each switch with the following permutation gives
$T(A_i,B_i\circ g_i^{-1})$. Hence
Lemma~\ref{lem:agreement} gives
\[
                     B_i=A_{i+1}\circ g_i.                       \tag{6}
\]
Transporting $B_i$ by these permutations now assigns ranks to
every intermediate data position.

Every test must be true. Suppose a link goes from rank $p$ to
rank $q>p$, or is strict with $q=p$. Follow the link and the
remaining permutations. At the next switch go back to rank $p$,
strictly if $q>p$. Then follow rank $p$ for the rest of the
circle. Each switch has all links between positions of equal
rank. Thus one can choose the rank-$p$ position leading to the
source of the test on return, creating a strict circular trace.
This is a contradiction.

Consequently the comparisons and the switches describe an actual
execution. In particular a guessed switch input is the sorted list
of the matrix being left. A full enumeration has $M_s$ rounds,
with exactly one matrix wrap. The number of rounds is therefore
$M_s$ times the number of wraps, which is positive. Conversely,
follow the whole enumeration. Its ranks weakly decrease on all
links and strictly on the marked links, giving a bad period.
\end{proof}

\subsection{A small alphabet with an exact count}\label{sec:blocks}

There is a direct way to turn compatible multiplicities into
an exact period without storing a switch program in the control.
It also gives modest-sized examples exceeding the matching
bound. The following construction uses a growing alphabet.
Unlike the binary simulation below, it spends no positions on
checking a program.

\begin{thm}[Independent blocks]\label{thm:blocks}
Split $m=d_1+\cdots+d_b$. In block $j$ choose any nonempty
compatible list $\mathcal H_j$ of distinct compositions of $d_j$
into a fixed number $r_j$ of parts. Put $H_j=|\mathcal H_j|$.
There are at most
$\binom m2+1+\sum_j(H_j-1)$ matrices on one control for which
the shortest bad period has length exactly
\[
           m!\prod_{j=1}^b
             \left(\sum_{\alpha\in\mathcal H_j}
                         \frac{1}{\prod_{a=1}^{r_j}\alpha_a!}\right).
\]
Every bad period has length divisible by this integer.
\end{thm}
\begin{proof}
Order the ranks by block and within block. A configuration
consists of a choice of one composition per block, followed by
an arbitrary arrangement of the resulting multiset over the $m$
positions. This gives the displayed count by the multinomial
formula. Enumerate the tuples of compositions by a mixed-radix
counter, block one least significant. Within each tuple enumerate
the arrangements in lexicographic order.

For every $1\le i<j\le m$ use the same permutation as in
Theorem~\ref{thm:matching} with tests
\[
             a_{i+1}\ge\cdots\ge a_m,\qquad
             a_j>a_i,\qquad a_i\ge a_{j+1}\ \text{if }j<m .
\]
A weak test adds a weak link to the permuted target. The tests
are precisely those for one multiset successor. At the final
arrangement use a switch letter. Its first operation is reversal,
so that blocks are now consecutive in increasing order.
The rest of the same matrix acts as follows.
\begin{itemize}
\item Choose an increment of the tuple as in
Theorem~\ref{thm:radix}, including the full wrap. A block
that changes or resets is called active. This includes a reset
of a one-element list when carrying through it.
For each active block use $T(A,A')$ on the increasing arrangements
of its tested old and prescribed new compositions.
\item On an idle block keep the identity and add all weak links
from later to earlier positions. These test that the arrangement
is nondecreasing. From every block add all strict links to
every earlier block.
\end{itemize}
There are $1+\sum_j(H_j-1)$ switches. The reversal is included
by permuting the rows of the described matrix. The intended
enumeration gives a bad word since its periodic ranks satisfy
all links.

Conversely, any bad word must contain a switch, by the
no-switch argument in Lemma~\ref{lem:run}. First discard the
tests on permutation steps, retaining the permutation links.
Between the output of one switch and the next switch after
reversal there is now a bijection of positions.

We claim that these bijections preserve the blocks. Fix a
boundary immediately before block $j$ and let $c$ be the
number of positions in earlier blocks. On the output side of
every switch consider the first $c$ positions and the first
position of block $j$. At least one of these $c+1$ positions
is carried to an input in block $j$ or later at the next
switch. Choose such a position at each cut. The choices form
a circular trace, since every input in block $j$ can reach
the first output in that block, and all links to earlier
blocks are present. A crossing from an earlier output to a
later input could be chosen and would make the link into
that output strict. Thus there are no such crossings.
Equal sizes then give equality of the initial blocks on the
two sides of the bijections, for each boundary.

Block one is active at every switch. For any block active
somewhere, retain just the permutations inside it between
its active switches, deleting the idle weak tests temporarily.
The calculation of Lemma~\ref{lem:run} and compatibility give
agreement of the local ranks across each intervening segment.
The active changes must therefore follow the cyclic list of
that block, independently of other blocks. In particular
there is at least one wrap of the block. Each wrap activates
the next block if there is one, so by induction every block
is active somewhere. This argument also covers lists of size one.

Transport the resulting ranks to every cut. A false test
within a block would give a strict circular trace by returning
to its source rank at the next active switch of that block,
exactly as in Lemma~\ref{lem:run}. A false test across blocks
would jump to a later block, from which the very next switch
allows a strict return to the original block and rank.
When closing the trace one can choose the desired position
of that rank at an active switch of its block. Thus all tests,
including those on idle blocks, hold. The word follows the
stated enumeration and the circular assignment of ranks returns
to the same configuration. This proves divisibility and equality.
\end{proof}

\begin{cor}[Eleven positions]\label{cor:eleven}
For every $m\ge1$ a one-control family with at most
$\binom m2+1+4\lfloor m/11\rfloor$ letters has shortest bad period
\[
                            m!(7/6)^{\lfloor m/11\rfloor}.
\]
In particular $60$ letters on $11$ positions give $46\,569\,600$.
\end{cor}
\begin{proof}
Use blocks of eleven and make any remaining positions singleton
blocks. The palindromic compositions of eleven into nine parts
add two units to the all-ones vector. Either double a symmetric
pair, with four choices, or triple the middle part. Their
combined weight is $4/4+1/6=7/6$. Apply
Lemma~\ref{lem:pal} and Theorem~\ref{thm:blocks}.
\end{proof}

\subsection{Streaming a switch}\label{sec:stream}

The switch must be implemented without storing a complete matrix
or enumerating its possible values in the finite control. We give
the details since the cost of the storage affects the exponential
factor in the result.

Subtract one from all matrix entries. The remaining matrix is
nonnegative, with row sums $s-h$ and fixed column sums differing
by at most one. For a partially filled row let $R$ be its unfilled
sum and $u_a,\ldots,u_h$ the available column amounts from the
current column onwards. The possible next entries form the interval
\[
           \max\{0,R-\sum_{j>a}u_j\}
             \ \le x\le\ \min\{R,u_a\}.                          \tag{7}\label{eq:feasible}
\]
Necessity follows from the margins. Conversely one can finish the
row within the remaining capacities. Distribute the residual column
sums into later rows greedily, since there are no individual cell
bounds beyond nonnegativity. The remaining row and column sums have
equal totals. This proves sufficiency, including the last row.

Guess the entries of two matrices in parallel, checking \eqref{eq:feasible}
on each track separately. Before a guessed pivot their entries
agree. At the pivot increase the entry by one, checking feasibility.
After the pivot the first track always uses its greatest feasible
entry and the second its least. The wrap alternative uses these
two greedy choices from the beginning with no pivot. Enforce
exactly one pivot in the nonwrap case. Check all margins at the
end. The interval assertion proves that this recognizes exactly
cyclic succession. Indeed a larger feasible change later would
contradict maximality of the first suffix, and the second suffix
makes the change minimal. Only two vectors of $h$ residual column
sums, the current pair of rows and a fixed number of index and sum
registers are needed. All entries fit in $[0,d]$. The initial totals
are computed by division of $d$ by $h$ with remainder, followed
by subtraction of $s$ per column.

For a sorted configuration a row occupies a fixed interval of $s$
data positions. Use $s$ further buffer positions. To realize the
part of $T$ within one row, erase all incoming information in the
buffer by deleting its identity links, then swap the row with the
buffer. For each buffer position and each destination of that row,
use the two row descriptions to add the required weak or strict
link to an otherwise identity step, omitting absent links.
These links all run from the buffer to the row, so no two can
compose. Delete the buffer identities again. Other rows retain
their data. After processing all rows, add strict links on the
identity from every position of each later row to every position
of each earlier row. Each source position had a weak path to
some position of its own row, so this gives every required
cross-row link. Any additional composite crosses only downwards.
The product on the data is precisely the desired $T$, and no
buffer path can survive a switch. Between switches the buffer
is idle.

All scans in this description have a fixed nesting depth. A row
entry of value $x$ can be guessed by a loop of at most $d$ unit
increments. A violated check has no successor. The storage used
is $O(s)$ bounded integer registers. Section~\ref{sec:memory}
explains why this costs only $O(s)$ additional positions, even
though the integers have logarithmic bit length.

\section{Two letters and one control}\label{sec:binary}

The counters so far use a growing alphabet or an explicit control
program. We show that both can be implemented with two letters.
Encoding a fixed program over the array will cost only
logarithmically many positions. For the ordered-partition program
we must also allow working storage of order the square root of
the data size. We exploit the fact that a period is tested on
\emph{every} periodic trajectory. This distributes the checks
of register values over the phases of a finite clock.

\begin{thm}[Binary periods]\label{thm:binary}
Let $L_m$ be the greatest finite shortest bad period on one control
with two total tagged backwards functions of width $m$. Let $B_m$
be the analogous quantity for two arbitrary matrices. Then

\begin{align*}
 \frac{3^{m/3}}{m^{O(1)}} &\ \le\ L_m\ \le\ (m^2+2)3^{m/3},\\
 F_m\exp(-O(\sqrt m\log m)) &\ \le\ B_m\ \le\ (m^2+2)F_m .
\end{align*}
In particular $\lim_m L_m^{1/m}=3^{1/3}$ and
$\lim_m (B_m/m!)^{1/m}=1/\ln2$.
\end{thm}

For this section describe links in the reading direction of the
machine. Reverse the control word and transpose its links to obtain
the usual presentation. Circular traces reverse at the same time,
so the test is unchanged. A deterministic total machine in this
convention is a total backwards function in the presentation.
Several disjoint sets of positions run in parallel on a common
alphabet. A word is bad on the union exactly when it is bad on each
set.

\subsection{Verifying control with logarithmically many positions}

We use programs with a fixed number of registers containing
nonnegative integers bounded by a fixed polynomial in a parameter
$k$. A fixed finite list of instruction schemes controls the
registers. Permitted tests are comparisons between registers or
with specified constants. Updates can copy, add or subtract one,
or assign a specified constant. Conjunctions of a fixed number of
these tests and updates are allowed. The program location is a
finite label. Every instruction also issues an operation on a
separate array. Choices between operations may use tests on that
array, which are enforced by its trace links. Register tests are
enforced separately by the following construction.

\begin{lem}[Synchronous checks]\label{lem:checks}
Suppose the number of register bits needed per register is
$O(\log k)$. Choose a power of two $l=O(\log k)$ with at least one
more position than that number. There is a fixed finite alphabet
and a disjoint union of total tagged functions on $O(l)$ positions
whose bad cyclic words are precisely encodings of closed walks of
the register program, up to rotation. Each instruction is encoded
in a frame of length $l$. Its first symbol specifies the array
operation. The alphabet and constants in $O(l)$ are independent
of $k$ when the number of registers and instruction schemes is fixed.
\end{lem}
\begin{proof}
A header specifies an instruction scheme including its old and
new location. The other $l-1$ symbols give, in order from low to
high bits, one column of the old and new registers in parallel.
Use leading zeroes at the high end. The alphabet is fixed because
there are a constant number of registers and schemes.

A deterministic checker is reset by each header to the start of
its indicated frame. It checks the preceding frame at that reset,
tagging the transition strict for an incorrect length, invalid
data or an incompatible next location. It also checks the register
range. More explicitly its state contains a column index capped at
overflow, the finite instruction, an error flag and a fixed finite
list of comparison signs and carries. Equality and copying are
columnwise tests. A comparison sign is overwritten by a more
significant difference. Addition of one starts with carry one and
checks the new bit and the next carry, requiring final carry zero.
Subtraction is checked by interchanging the sides. The bits of
specified constants are hardwired at the column index. A frame
ending early or continuing too long is rejected at the next header.
All non-header transitions may be weak. This uses $O(l)$ states.
A further point is fixed strictly on non-headers and enters the
checker on a header, with no transition back. Thus a bad word must
have a header. With a header, the checker has a resetting transition
every period, so any invalid frame or location test gives a strict
periodic orbit.

It remains to identify the new registers with the next old registers.
For each register use $2l$ states $(i,b)$ with $i$ a phase modulo
$l$ and $b$ a bit. Every symbol increments the phase. At phase zero
on data, compare $b$ with the old bit, tagging a mismatch strict,
and replace it by the new bit. Otherwise preserve $b$ weakly.
Once frame lengths are correct, each phase offset samples one fixed
column in successive frames. Every data column is sampled by some
periodic trajectory, because every visit overwrites $b$ with the
new bit. A mismatch is therefore detected even if a single choice
of phase would miss it. The offset sampling the header stays weak.
All these functions are total. Their disjoint union has exactly
the stated property.
\end{proof}

\subsection{Selection by the run length of one letter}

Let the array have $k$ cells and a fixed number of positions per
cell. Each symbol first acts locally on the first one or two cells
and then rotates the array one cell, by $R$. Data symbols have
trivial local action. The checks of Lemma~\ref{lem:checks} act on
disjoint positions. Across a frame the array action is thus the
header operation followed by $R^l$.

\begin{lem}[Binary encoding]\label{lem:two}
If the decoded alphabet has constant size $a_0$, the array and the
checkers can be replaced by two letters $u,v$, with only $O(l)$
additional positions. Bad periods must contain $v$. Starting
immediately after a $v$, decode each $u^a v$ by the symbol numbered
$a\bmod a_0$. A period is bad exactly when its decoded period is bad.
The construction preserves total functions when the local actions
are total functions.
\end{lem}
\begin{proof}
For each checker position and each position in the local window
use $a_0$ copies numbered $0,\ldots,a_0-1$. The rest of the array
has a single copy. Letter $u$ cycles the copies weakly and fixes
the rest weakly. Letter $v$ from copy $i$ performs the action of
symbol $i$, including the rotation on the array, and sends every
result to copy zero when copies exist. On the other array positions
$v$ just rotates, independent of the symbol. Tags are inherited.
Add a point fixed strictly by $u$ and sent by $v$ into a checker
with no return. A closed word containing $v$ can have periodic
trajectories only at base copies or uncopied positions at cuts
immediately after $v$. On these cuts the routes, including strict
tags accumulated between cuts, agree exactly with the decoded
operations. This works also for several possible local links.
Every decoded word has an encoding using between one and $a_0$
letters per symbol.
\end{proof}

\subsection{Integer storage in a permutation}\label{sec:memory}

We use the array itself to store the nonconstant number of small
integers in Section~\ref{sec:stream}. Its storage region is separate
from the data and buffer at the boundaries of instructions. Within
that region the only actions are weak permutations and strict tests.

\begin{lem}[Storage]\label{lem:storage}
For $s\ge2$ an array of $O(s)$ tokens suffices for random reads
and writes of $O(s)$ integer registers in $[0,s^2]$. Only constantly
many further integer counters of polynomial range are required.
The program uses a fixed list of instruction schemes. On a bad
closed execution the reads and writes are correct after repeating
the execution through the order of its net storage permutation.
\end{lem}
\begin{proof}
Use $s$ base positions followed by one position for each base-$s$
digit to be stored. Three digits suffice per register. For each
storage position $p>s$ define
\[
             d_p=\#\{j<p:\text{the token at }j
                                   \text{ is smaller than the token at }p\}.
\]
Initially the digits may be outside the prescribed range. Write
to them before reading them. The possible ranks $0,\ldots,p-1$
include all the prescribed digits.

Read by scanning the prefix and counting successful comparisons.
To lower $d_p$ by one, find the greatest token smaller than the
current one among the first $p$ positions, and swap it with the
token at $p$. To raise $d_p$ by one use the least larger token
instead. Such a neighbour exists whenever that step is needed.
In both cases the relative order on positions strictly before $p$
is unchanged, and the set of tokens at the first $p$ positions
is unchanged. Hence every other digit is preserved, including
digits at later positions. Repeat until the desired rank is reached.
The number of swaps is bounded by the size of the array.

The base conversions can use repeated addition or subtraction
by unit loops, with separate counters for the loop indices.
Indices of the three slots of a register are computed by fixed
multiples and shifts of the register number. To find a neighbour,
scan with a candidate index and a flag for whether a candidate
has been found. Comparisons of equal indices can be decided by
the control. A missing required neighbour blocks the instruction.
Use bounded loops even when incorrect comparison guesses are made.

For correctness cut at instruction boundaries. Throughout the storage
region a rejected comparison would be a strict link in the wrong
direction. More precisely, by Lemma~\ref{lem:compare} all comparison
outcomes on a bad closed execution, repeated through the order of
its storage permutation, hold in a common strict order of the
storage tokens. The preceding calculation is then the ordinary
rank calculation in that order. Conversely any actual execution
on distinct ordered tokens is realized by the permutation links
and the appropriate tests. An execution returning each token to
its place has no strict circular trace in this region.
\end{proof}

\subsection{Compiling the two counters}\label{sec:compile}

\begin{proof}[Proof of Theorem~\ref{thm:binary}]
Use odd $k$ throughout, so $R^l$ visits every cell in one sweep.
A register counts the current frame within a sweep of $k$ frames.
Use three positions per cell for the first program. At the start
of every sweep set a carry to one. With carry one issue one of
the local tests and updates
\[
    0\mapsto 1,\qquad 1\mapsto 2,\qquad 2\mapsto 0,
\]
implemented as in Theorem~\ref{thm:radix}, on the first cell before
rotation. Only the third choice preserves the carry. With carry
zero issue the weak identity locally. At the wrap of the sweep
counter discard any final carry and start another increment.

Any valid closed register run contains a whole number of sweeps,
after rotation to a sweep boundary. In each sweep the same
successive cells are tested in the order of the rotation by $l$.
At sweep boundaries their locations are restored. Each touched
cell has a unique periodic digit trajectory because a test maps
all its digits to a single digit. The absence of strict periodic
links therefore says exactly that the tests of every sweep are
consistent with the current digits. Untouched digits may be given
arbitrary values. The sweeps add one modulo $3^k$, so a bad period
has at least $3^k$ sweeps. The complete counter run supplies one.
Lemmas~\ref{lem:checks} and~\ref{lem:two} give two total letters
on $3k+O(\log k)$ positions. Choose the largest admissible odd $k$
using this bound, so $k=m/3-O(\log m)$, and pad by weak fixed
points.

\smallskip\noindent
\emph{The general case.}
Take one position per cell. Use the program of
Sections~\ref{sec:program}--\ref{sec:stream} on $s^2$ data cells,
$s$ buffer cells and the storage region of Lemma~\ref{lem:storage}.
Add an idle position if needed to make $k$ odd. Thus $k=s^2+O(s)$.
The local operations are the identity, an adjacent swap, deletion
of a single identity link, and addition to the identity of a weak
or strict link in either direction between the first two cells.

We detail the implementation of arbitrary indices. An ordinary
one-cell rotation takes $a$ idle frames with $1\le a\le k$ and
$al\equiv1\bmod k$. A local operation with no net rotation takes
one frame followed by $k-1$ idle frames. The integer $a$ is a
constant of the instance with at most $\lceil\log_2(k+1)\rceil$
bits, so register widths may be fixed before choosing $l$.
Rotate an adjacent pair to the front, operate and rotate back.
For an operation on $i<j$, move position $j$ down to $i+1$ by
adjacent swaps, operate, and undo those swaps. This implements
the conjugated operation, including a transposition if the local
operation is a swap. It works also when the moved positions pass
through another region of the array. Reversals exchange outer pairs
in turn. No unintended inter-region link remains in an instruction
product.

There is a fixed list of bounded loops for the pivot search,
the suffix reversal, the two margin scans, the application of
the row links, and the storage operations. All access to long
lists uses Lemma~\ref{lem:storage}. The constants $s,h,k,l$ and
the initial column quotients and remainders can be hardwired as
binary constants of the comparison and assignment schemes. In
particular no table of shapes or data-dependent program locations
is needed. Loops can be inlined to constant nesting depth. Give
each loop a private index, advanced by a unit step, and guard
each back edge by its range test. For a loop that may finish early
use its worst-case polynomial bound as a separate countdown,
blocking overflow. The innermost loops terminate from every
in-range index, and induction outwards gives the same property
for every routine. All locations outside those loops advance
towards the next round. At a switch the long registers are initialized
before their first read. Thus a closed run cannot hide in a
subroutine, even with arbitrary guesses.

Take a bad binary period. Rotate and decode it at a $v$-cut by
Lemma~\ref{lem:two}, then at a header by Lemma~\ref{lem:checks},
and finally at a round boundary. These choices do not require
powering the word. At whole instruction boundaries the array
products separate into the stated regions. Repeat the decoded
walk $z$ times through the order of the storage permutation.
All its storage answers are then simultaneously correct by
Lemma~\ref{lem:storage}. If a switch is present, one may start at
the initialization of that switch. If none is present, the data
comparisons alone already contradict an endless strict increase
of the arrangements, as in Lemma~\ref{lem:run}.

Let $u$ count rounds and $w$ count complete matrix wraps
\emph{before} these repetitions. Both are counts of specified
instruction labels. The checks of the streamed switches are
now valid, and deleting partial instruction boundaries preserves
the test for a strict circular trace by matrix multiplication.
Lemma~\ref{lem:run} therefore gives
\[
                             zu=M_s zw,\qquad w>0.
\]
Cancelling $z$ is essential. The order of the storage permutation
need not be small. Every round consumes at least one binary
symbol, so the original period has length at least $M_s$.

Conversely execute the complete enumeration repeatedly, with
true comparisons, correctly guessed matrices and distinct ordered
storage tokens. At boundaries of full enumerations the control,
registers and arrangement of storage tokens take only finitely
many values. Choose two equal boundaries. The intervening execution
is closed and bad on the storage by Lemma~\ref{lem:storage} and on
the data by Lemma~\ref{lem:run}. The buffer is erased at every
switch. The checkers and binary encoding preserve badness.

The whole construction has $s^2+O(s)$ positions. For a given
sufficiently large $m$ choose $s=\lfloor\sqrt m\rfloor-C$ for a
sufficiently large fixed integer $C$, and pad with weak fixed
points. Then $m-s^2=O(\sqrt m)$. By (4) and Lemma~\ref{lem:balanced},
\[
                M_s\ge F_m\exp\big(-O(\sqrt m\log m)\big).
\]
The two upper bounds come from Corollaries~\ref{cor:fanlength}
and~\ref{cor:general}.
\end{proof}

\begin{rem}[Locations of strict links]\label{rem:targets}
In the machine direction of the general construction, the set of
all \emph{targets} of strict links in the two matrices has size
$O(\log m)$. The checker copies account for $O(l)$ positions.
Every strict array action takes place inside the first two cells
before the one-cell rotation. The copies of that window and its
rotated image occupy only constantly many positions. The extra
point for a missing $v$ contributes one. The same count holds for
sources. This statement concerns the two actual matrices, even
though the products realizing a switch may have many strict links.
\end{rem}

\begin{cor}[Two matrices with control]\label{cor:binaryseth}
The conditional lower bounds of Theorem~\ref{thm:seth} also hold
for graphs labelling all their edges from a set of just two matrices.
In the first case these may be total backwards functions.
\end{cor}
\begin{proof}
When explicit control is available it can spell out each instruction,
so the checkers of Lemma~\ref{lem:checks} are unnecessary. For the
ternary reduction rotate all digit cells by one per decoded step,
using as local action the weak identity or the retraction onto one
of the three digits, strict at the changed points. One full rotation
implements the required simultaneous writes and restores locations.
For the general reduction rotate individual tokens. Implement a
local swap or a local test with no net rotation by completing a
full turn with idle steps. The adjacent operations described above
then implement each required comparison. In either construction
the decoded alphabet is constant. Use the local window construction
of Lemma~\ref{lem:two} without checkers or extra point. A control
edge becomes its own directed path spelling the specified code, so
every closed walk rotates to a sequence of complete instructions
containing $v$. At instruction cuts the only periodic positions are
base copies or uncopied cells. The extra width is constant and the
control growth is polynomial. Neither change affects the two
exponential lower bounds.
\end{proof}

\begin{cor}[Two matrices without control]\label{cor:binaryspace}
With one control and just two total backward maps, deciding $\SC$
is $\ps$-complete. With one such map it is decidable in linear
time in the functional graph representation.
\end{cor}
\begin{proof}
Take the $s$-letter instance of Theorem~\ref{thm:space}. Give
\emph{every} position $s$ copies. In the machine direction, $u$
cycles the copies weakly and $v$ acts by the selected letter and
returns to copy zero. One extra position is fixed strictly by $u$
and goes by $v$ to any base copy, with no route back. Any bad
period must contain $v$. As in Lemma~\ref{lem:two}, at the cuts
after $v$ only base copies can be periodic. The word is bad if
and only if the word of selected letters is bad. Every word can
be encoded, and even with $s$ furnished by the input the new
width $sm+1$ is polynomial. The space upper bound is unchanged.
With one map simply test its cyclic points for a strict link,
using deletion of points of indegree zero in the functional graph.
\end{proof}

\subsection{Two letters and no external control under SETH}\label{sec:rom}

A binary encoding of individual tests does not by itself remove
the polynomial control graph in the satisfiability reduction. A
separate problem is where to put the input formula. We use a
relation to store its bits.

\begin{lem}[Reading a table]\label{lem:read}
A fixed table of $T\ge1$ bits can be read by a constant collection
of commands on $2\lceil\sqrt T\rceil+1$ additional positions.
On a cyclic sequence of complete queries there is a strict circular
trace over a power exactly when some guessed bit is incorrect.
The table commands have just one possible target of a strict link.
\end{lem}
\begin{proof}
Put $b=\lceil\sqrt T\rceil$ and pad the data to a square $D$ of
side $b$, indexed from zero. Use a position $p$, row positions
$R_0,\ldots,R_{b-1}$ and column positions $C_0,\ldots,C_{b-1}$.
Always keep the weak loop at $p$. A query of $D_{ij}$ with guess
$z$ consists of the following commands. Only the stated links
and the loop at $p$ are used.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Start by adding $p\to R_0$ weakly, killing all former row
and column paths.
\item Rotate the row positions forward $i$ times by one, weakly.
\item Use the letter for $z$ with all weak arrows $R_a\to C_c$
such that $D_{ac}\ne z$.
\item Rotate the column positions backwards $j$ times by one,
weakly. Finish by adding $C_0\to p$ strictly.
\end{enumerate}
At the cuts just after complete queries the only possible periodic
position is $p$. There is a strict route from $p$ to $p$ precisely
when the selected row had an arrow to the selected column.
Other program steps may insert identities throughout.
\end{proof}

\begin{thm}\label{thm:binaryhard}
Under SETH, for no $\varepsilon>0$ is there a deterministic
$O^*(2^{(1-\varepsilon)m\log_2 m})$ decision algorithm for two
arbitrary matrices on one control of width $m$. In the hard family
only $O(\log m)$ positions are targets of strict edges, using
the machine reading direction.
\end{thm}
\begin{proof}
Fix $0<\varepsilon<1$ and suppose such an algorithm exists.
For each fixed clause width $K$, the sparsification lemma
\cite[Corollary 1]{IPZ} with parameter $\varepsilon/4$ reduces a
formula on $r$ variables to at most $2^{\varepsilon r/4}$ formulas
with $O_{K,\varepsilon}(r)$ clauses each. It takes polynomial time
times this same factor. We treat empty and vacuous clauses in
preprocessing, and pad short nonempty clauses by repeating a literal.

As in Theorem~\ref{thm:seth}, let $k$ be least with
$\sum_{i\le k}\lfloor\log_2 i\rfloor\ge r$. Store each literal as a
record giving its token index $i$, the position of its bit in $d_i$,
and its required truth value. Use constant record length within
an instance, $O(\log(r+2))$ bits, with leading zeros allowed.
The entire formula needs $T=O_{K,\varepsilon}(r\log(r+2))$ bits.
Use the table of Lemma~\ref{lem:read}.

A finite register program cycles through the clauses, choosing
one of their $K$ entries and reading its record by guessing and
checking each bit. The program itself computes row and column
addresses. For example, form a linear address by repeated addition
and divide by $b$ by repeated subtraction, using unit loops.
Recover fields by doubling and adding a bit. All variables have
polynomial range. Reject invalid indices by blocking. Scan
$j<i$, guessing the order of tokens $j$ and $i$ by a strict test
on the identity and counting the smaller ones. Check the specified
bit by successive halvings and parity tests, implemented by
bounded subtraction loops. Advance only on success. The program
uses a fixed number of registers for fixed $K$ and has no closed
walk avoiding a full clause lap. As in Section~\ref{sec:compile},
each scan initializes private bounded loop indices and each lap
reinitializes its working registers. Include a reset to a fixed
register state at the end of a lap.

Implement the token comparisons by adjacent operations on an odd
array of $k$ or $k+1$ positions, restoring their order after each
test. Use Lemmas~\ref{lem:checks} and~\ref{lem:two}. The header
commands also specify the table operation. All data symbols and
idle instructions act identically on the table. Give each table
position the constant number of copies used for checker positions
in Lemma~\ref{lem:two}. The proof there requires a common rotation
only on the large token array. For the other disjoint positions
the copies simulate arbitrary relations. Code words with no $v$
are still excluded. No formula-dependent alphabet is needed.
All descriptions, including the two explicit matrices, are
constructible in polynomial time.

A bad binary period now gives a correct closed computation on the
registers. All literal reads are correct, since an incorrect one
creates a strict return to the table position $p$. The weak net
permutation at each token comparison is the identity. Thus the
comparisons admit a common linear order, giving one assignment
satisfying all clauses. Conversely a satisfying assignment extends
to an order as before. Use the actual comparison results and choose
one satisfied literal per clause. A complete lap encodes a bad
period. In the converse direction a temporary swap is undone, so
the token used in each test is the stipulated one.

The two matrices have width
\[
       m=k+O_{K,\varepsilon}(\sqrt{r\log(r+2)}+\log(r+2))
          =k+o(k).
\]
Since $k\log_2 k=r+o(r)$, the proposed algorithm, including
sparsification, takes time $O^*(2^{(1-\varepsilon/2)r})$ for all
sufficiently large $r$ at every fixed $K$. This contradicts SETH.
The strict targets are those of Remark~\ref{rem:targets} and at
most a constant number of copies of $p$.
\end{proof}

\section{Nonuniversality and the period of a rejected word}\label{sec:buchi}

A transition-B\"uchi automaton has a finite set $Q$, an initial
subset $I$ and, for each input letter, a relation on $Q$ with
some transitions marked. A word is accepted if a run from $I$
consumes it and takes infinitely many marked transitions.
In a state-B\"uchi automaton we mark transitions entering an
accepting state. Missing transitions are allowed. For a nonuniversal
automaton $\mathcal A$ write
\[
 p(\mathcal A)=\min\{|v|: u\in\Sigma^*,\ v\in\Sigma^+,\
                           uv^\omega\notin L(\mathcal A)\}.
\]
The prefix is unrestricted. In particular a long start-up phase
does not suffice for a lower bound.

\subsection{Reachable sets and profiles}

A trace for infinite descent may begin on a suffix. An automaton
run must start in $I$. Ignoring this difference can change even
the yes or no answer. For example, an unreachable marked loop
does not make the word accepted. We incorporate reachability
before forming the ordered classes.

\begin{thm}\label{thm:ba}
For $q=|Q|\ge1$, universality of transition-B\"uchi automata can
be decided in deterministic time $O^*(F_q)$. In case of failure
one can return a rejected $uv^\omega$ with
\[
                 |u|<2^q,\qquad
                 1\le |v|\le 2(q^2+2)F_q .
\]
When all states are initial and every letter contains a matching,
the exact worst value of $p(\mathcal A)$ is $q!$.
\end{thm}
\begin{proof}
Use the reachable subsets $S$ starting at $I$ as controls, with
positions $S$ at that control. A letter leads to its full successor
set $S'$ and carries the given links restricted to $S\times S'$,
marking strict links precisely on marked transitions. Keep the
empty set if reached. A progressing suffix trace can be prefixed
by a run from $I$ to its starting position by the definition of the
reachable subset. The converse follows by taking the accepting run
itself. Hence nonuniversality is exactly the existence of a bad
period in this graph. For completeness, on any rejected word
use the usual infinite Ramsey argument on pairs of cuts, coloured
by their endpoint subsets and transition product. A homogeneous
subsequence gives a reachable idempotent period with no strict
diagonal, since otherwise the homogeneous blocks could be
concatenated into an accepting run. This last argument identifies
the infinite-word specification. The algorithm works on finite
graphs alone.

A profile over $S$ is an ordered partition of $S$. The number of
pairs of a subset and such a partition is
\[
                     \sum_{i=0}^q \binom qi F_i = 2F_q .
\]
For $S=Q$ there are $F_q$ choices. Otherwise append $Q\setminus S$
as the last nonempty class to obtain a bijection with all ordered
partitions of $Q$. This also accounts for $S=\varnothing$.
Build the profiles directly from the initial subset, with at most
one outgoing edge per letter from each profile. The per-state
work is polynomial in the \emph{automaton} description. Apply the
ordered search, using Corollary~\ref{cor:general} for the period.
For its starting subset choose a shortest access word in the
ordinary subset graph. No initial profile has to be reproduced
by that prefix, since the closed walk is bad after projection.
This gives the asserted prefix bound. With all states initial and
a matching in each letter the only reachable subset is $Q$.
Theorem~\ref{thm:matching} applies and its examples realize equality.
\end{proof}

\subsection{A single initial state and two letters}

\begin{lem}[Starting late and recording a visit]\label{lem:wait}
Let $\mathcal M$ be a family of matrices on one control with $m$
positions. Suppose that $a$ positions are targets of at least one
strict edge in the union of the matrices. There is a state-B\"uchi
automaton on the same alphabet with one initial state, $m+a+1$
states and $a$ accepting states such that
\[
                   uv^\omega\text{ is rejected}
                   \quad\Longleftrightarrow\quad
                   v\text{ is bad}
\]
for every finite $u$ and every nonempty $v$. It is universal if
and only if $\mathcal M$ satisfies $\SC$.
\end{lem}
\begin{proof}
Use one nonaccepting waiting state as initial state. On each letter
it may stay or move to the unmarked copy of any position.
There is no return to the waiting state. Give only the $a$ specified
targets a second, accepting copy. From either copy of a position
follow the matrix links, entering the second copy on strict links
and the unmarked copy on weak ones. Thus every accepted word has
a progressing suffix trace. Conversely one may drop the first
edge of such a trace if necessary, enter its next position from
the waiting state and keep all remaining links.

On a repeated period a strict circular trace over a power can
be followed after waiting for a suitable period boundary. In the
opposite direction sample an accepting run at these boundaries.
Some position recurs infinitely often after the run leaves the
waiting state. Two returns enclosing a strict step give a strict
circular trace. This proves the equivalence independently of $u$.
The assertion about all words follows by the global size-change
criterion or by the homogeneous-subsequence argument just given.
\end{proof}

\begin{thm}[Binary B\"uchi bounds]\label{thm:final}
Let $P_q$ be the maximum of $p(\mathcal A)$ over nonuniversal
state-B\"uchi automata with $q$ states, one initial state and a
binary alphabet. Then
\[
   F_q \exp\big(-O(\sqrt q\log q)\big)\le P_q
                \le 2(q^2+2)F_q,\qquad
   \lim_{q\to\infty}\left(\frac{P_q}{q!}\right)^{1/q}=\frac1{\ln2}.
\]
Moreover, under SETH there is no deterministic universality test
for these automata taking $O^*(2^{(1-\varepsilon)q\log_2 q})$
time for any $\varepsilon>0$. Both lower bounds hold with only
$O(\log q)$ accepting states.
\end{thm}
\begin{proof}
The upper bound follows from Theorem~\ref{thm:ba}.
Use the two matrices of Theorem~\ref{thm:binary} in their machine
direction. Reversing the word and transposing both matrices
preserves the set of attainable bad lengths. By
Remark~\ref{rem:targets} and Lemma~\ref{lem:wait} the extra number
of states is $O(\log m)$, including the sole initial state.
Choose $m=q-\lceil C\log_2(q+1)\rceil$ for a sufficiently large
constant $C$, and pad with unreachable nonaccepting states.
By (4) the loss in $\log F_q$ from this adjustment is only
$O((\log q)^2)$. The equivalence for \emph{every} prefix in
Lemma~\ref{lem:wait} gives the claimed lower bound, and (4)
gives the limit. The construction of Theorem~\ref{thm:binaryhard}
has the same target bound. Applying the lemma gives
$q=m+O(\log m)$ and $q\log_2 q=m\log_2 m+o(m)$.
Any fixed saving in the leading coefficient would therefore
contradict that theorem.
\end{proof}

The same upper and lower bounds apply to the largest minimum
\emph{total} length $|u|+|v|$, with the additive $2^q$ allowed
in the upper bound. In particular the cost of printing the period
alone forces the running time of any explicit witness procedure
to within a subexponential factor of our upper bound. The SETH
statement concerns decision, where nothing has to be printed.

\subsection{Sharing one accepting state}\label{sec:single}

There is a further restriction under which both binary lower
bounds survive. It is unsafe simply to identify the accepting
copies of Lemma~\ref{lem:wait}. A run could then resume at the
wrong position. We arrange a common target for the data, and
allow a visit initiated by the control only on evidence of a
finite error.

\begin{lem}[One accepting state]\label{lem:single}
For the unrestricted counter in Theorem~\ref{thm:binary} and
the satisfiability program in Theorem~\ref{thm:binaryhard}, one
can use a single-initial, single-accepting-state binary
B\"uchi automaton with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The counter uses $s^2+O(s)$ states. It is nonuniversal
and every rejected ultimately periodic word has period at least
$M_s$, regardless of prefix.
\item The satisfiability program uses $k+O_{K,\varepsilon}
(\sqrt{r\log(r+2)}+\log(r+2))$ states, with the parameters of
Theorem~\ref{thm:binaryhard}. It is nonuniversal exactly for
satisfiable instances.
\end{enumerate}
\end{lem}
\begin{proof}
Use the machine direction. Require every extra strict array
link to go from the first to the second of the two active cells.
The opposite direction is implemented by swapping these cells,
performing the test and swapping back, using the zero net rotation
routines. This includes strict links between the buffer and the
data. Hence every strict array link in the binary simulation
has the \emph{same} target $y$, namely the rotated second cell,
in base copy zero if copied. Keep this array simulation. Replace
the control checkers and the extra points for missing delimiters
by the following finite-error tests.

Write $a_0$ for the size of the fixed decoded alphabet. Require
canonical blocks $u^a v$ with $0\le a<a_0$. On a periodically
repeated word we allow an error search to begin anywhere, but
a test on decoded symbols starts only immediately after reading
a $v$. The following list gives nondeterministic finite-word
tests. A test signals only after reading an actual witness.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Look for $a_0$ consecutive $u$'s, or for $l$ consecutive
decoded symbols with no header.
\item Start on a header and check the next frame and the next
header by the length, location and arithmetic tests of
Lemma~\ref{lem:checks}. An early or missing next header is
detected at the first incorrect index.
\item Start on a data column, remember one specified new bit,
and compare it with the corresponding old bit $l$ decoded
steps later. On a correct sequence of frames the two columns
are aligned. Signal if the later symbol is a data column with
the wrong bit.
\item For the formula program only, start at a query start command
and follow the row and column route of Lemma~\ref{lem:read}
until its finish, signalling on the last link. The route has
no option to wait past a required command. Non-query identity
commands can be read in place. The tests in (b) and (c) already
ensure complete queries on any error-free periodic sequence.
\end{enumerate}
Items (a)--(c) use $O(l)$ states, including the distance counter
in (c), and (d) uses $O(\lceil\sqrt T\rceil)$ more. Decoding multiplies
these numbers by a constant. In particular an arbitrary initial
guess of a register bit is never enough to report an error.
On an infinite periodic tail an erroneous factor occurs arbitrarily
late. If no such factor occurs, the tail, read at its cyclic cuts,
decodes to a legal closed register computation with correct table
reads. Conversely every canonical repetition of a legal computation
has no such factor, including across block boundaries.

Use an initial nonaccepting state which may wait on either letter,
enter the array at any position or enter a nonaccepting error-search
state. The latter may wait or initiate a test. Give the single
accepting state $f$ precisely the following continuation options.
It may act on the next symbol as the array state $y$ would, or
pass on that symbol to the error-search state. All strict array
arrows enter $f$ instead of $y$. All error signals enter $f$.
No other transition enters $f$, and waiting in the error-search
state cannot lead back into the array without a signal.

If the periodic tail contains an erroneous factor, choose disjoint,
sufficiently separated occurrences and return to $f$ at each.
If the tail is error-free, a run entering error search sufficiently
late cannot visit $f$ again. Consequently infinitely many visits
are possible exactly when an array trace on a suffix uses
infinitely many strict links. This equivalence allows a finite
initial disturbance, even one in the middle of a code block.
On a periodic tail the array criterion is precisely a strict
circular trace over a power. A rejected period therefore decodes,
after rotation to a $v$-cut, into a bad execution of the program.
The number of decoded commands is at most the length of the
given period. Conversely a legal bad execution has an error-free
canonical encoding and is rejected. The wrap count and assignment
arguments in the two cited proofs give (i) and (ii).
For universality it suffices to consider ultimately periodic
witnesses by Theorem~\ref{thm:ba}.
\end{proof}

\begin{cor}\label{cor:single}
The limit, quantitative period bounds and conditional decision
lower bound in Theorem~\ref{thm:final} hold even with exactly
one accepting state. They also hold for complete automata in
this class.
\end{cor}
\begin{proof}
Apply Lemma~\ref{lem:single} and the same padding and estimates
as in the two binary lower bounds. Complete missing transitions
by entering a nonaccepting sink with no exits other than its loops.
This costs at most one state and does not change the language.
\end{proof}

\subsection{How many letters force a factorial period?}\label{sec:alphabet}

The binary examples above allow a letter to discard positions. We
now return to the setting of Theorem~\ref{thm:matching}. Throughout
this subsection and the next, $\mathcal A$ is a nonuniversal
transition-B\"uchi automaton on $q$ states, all initial, and each
of its $b$ letters contains a perfect matching. Every state is
reachable after every prefix. Consequently deleting the prefix
or rotating a period preserves rejection. Write $p=p(\mathcal A)$.

\begin{thm}[Alphabet size and the factorial bound]\label{thm:alphabet}
Under these hypotheses the following bounds hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $b=2$ and $q\ge3$, then $p\le 5q!/6$.
\item If $b\ge2$ and $q\ge4b+4$, then
\[
             p\le\left(1-\frac{1}{(2b(b-1))!}\right)q!.
\]
\end{enumerate}
In particular, attaining $q!$ for $q\ge3$ requires at least
$\lceil(q-3)/4\rceil$ letters.
\end{thm}

\paragraph{From ranks to linear orders.}
Choose a matching $\pi_a$ for each letter $a$, mapping old
positions to new ones. A vertex of the order graph is a list $x$
containing each integer from $1$ to $q$ once. A move labelled $a$
takes $x$ to $y$ with $y_{\pi_a(i)}=x_i$. A marked matching
edge disables the move. Otherwise its guard consists of the tests
\[
               x_i>x_j \qquad
               (i\ne j,\ i\longrightarrow\pi_a(j)
                  \text{ an edge of }a).
\]
Even unmarked off-matching edges give strict tests because the
entries are distinct. Discard contradictory guards. Along a cycle
the ranks never increase on any transition and drop on every
marked one. Thus the label of each cycle gives a rejected period.

Conversely, put the heights from Theorem~\ref{thm:matching} on a
shortest rejected period. Every chosen matching transports heights
unchanged. If two heights coincide, the multiset has at most
$q!/2$ arrangements, so splicing at equal lists gives $p\le q!/2$.
For $p>q!/2$ the heights are therefore distinct. Compressing them
to their relative ranks gives a cycle in the order graph. In this
case a cycle exists and every cycle has length at least $p$.
We may assume $p>q!/2$ in both parts of the theorem.

\begin{proof}[Proof of Theorem~\ref{thm:alphabet}\textup{(i)}]
An empty conjunction permits repetition of a single letter.
A single comparison holds on half the lists. Two distinct
comparisons hold together on at most a third, by counting the
orders of three or four positions involved. Hence at most
$5q!/6$ vertices enable a move if one guard contains two or more
tests. The same bound holds if a letter is disabled. Two single
comparisons have intersection of size at least $q!/6$ unless
they are opposite. Every cycle lies in the union of the guards.

Opposite comparisons define a function on all lists. The images
of the halves are themselves comparison halves. Applying the same
union bound to these images leaves only the bijective case.
Compose on the left with the inverse of the first position
permutation. The resulting map fixes the first half pointwise.
On the other half it acts by a position permutation preserving
that half, hence fixing both compared positions individually.

For $q=3$ this permutation is the identity, so the original map
is one position permutation of order at most three. For $q\ge4$
a transposition of two remaining positions acts on the second
half by $q!/4$ disjoint transpositions, an even number. On all
lists a position transposition acts by $q!/2$ transpositions,
also even. Factoring both position permutations into transpositions
shows that the original bijection is even. A single cycle of
length $q!$ is odd, so a shortest cycle has length at most $q!/2$.
\end{proof}

For more letters we need to bound the number of positions consulted
when choosing a move. The next lemma uses the linear form of
Rado's independent transversal theorem~\cite{Rado}.

\begin{lem}[Positions in a minimal cover]\label{lem:guardcover}
If $t$ guards cover all orders and none can be removed, their
comparisons involve at most $2(t-1)$ positions in total.
\end{lem}
\begin{proof}
For each guard $a$ let $E_a$ contain $e_j-e_i$ for each test
$x_i>x_j$, with $e_i$ the standard basis vectors. To violate
the guard is to make a linear functional positive on some member
of $E_a$. Strict inequalities persist under a small perturbation,
so we can always make the values on the basis distinct. Thus
every proper subfamily admits simultaneous violations but the
whole family does not.

Write $r(I)=\dim\operatorname{span}\bigcup_{a\in I}E_a$.
Recall why $r(I)\ge |I|$ for all $I$ suffices for independent
representatives. Induct on the number of sets, the singleton case
being immediate. For a nonempty proper tight subfamily choose its
representatives first and quotient by their span. The inequalities
for the remaining sets follow by adjoining the tight subfamily.
If there is no such subfamily, choose any nonzero vector in the
first set and quotient by its span. Each nonempty remaining
subfamily had at least one unit of slack and loses at most one
dimension. In either case lift the representatives from the quotient.

Choose $I$ maximizing $|I|-r(I)$. This maximum is positive,
since independent representatives could all be assigned value
one. If $I$ were proper, choose a functional violating all its
guards. For each set $J$ of remaining indices, maximality gives
$r(I\cup J)-r(I)\ge |J|$. Take representatives independent
modulo the span for $I$. Preserve the functional on this span
and assign one to the new representatives. Extending linearly
would violate every guard. Hence $I$ is the whole family and
its rank is at most $t-1$. A basis chosen from the differences
uses at most $2(t-1)$ positions and their union of supports
contains the support of every difference.
\end{proof}

\begin{lem}[Parity of order-dependent moves]\label{lem:guardparity}
Suppose a bijection $f$ of the $q!$ lists acts by a position
permutation selected solely by the order on a fixed set of $r$
positions. If $q\ge 2r+8$, then $f$ is even.
\end{lem}
\begin{proof}
Count inversions $x<y$ with $f(x)>f(y)$ in lexicographic order.
Group them by the two orders on the selected positions and by
the first indices of disagreement before and after applying $f$.
The two position permutations are now fixed. Identify entries of
$x$ and $y$ required to agree before either first disagreement,
pulling output positions back to their inputs. In a nonempty
group these identifications form a partial matching, since no
list repeats a value.

There are at least $q$ classes, each an $x$ singleton, a $y$
singleton or a matched pair. Protect classes touching the $2r$
selection entries or the four entries in the two decisive
comparisons. At least four classes remain. Choose two of the same
kind by a fixed rule on positions alone. Exchange their values,
in both lists simultaneously for matched pairs. This preserves
both lists as permutations, the prescribed equalities, the choices
of moves and the two decisive comparisons. The exchange is a
fixed-point-free involution within the group. Every group thus
has even size.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:alphabet}\textup{(ii)}]
If some order enables no move, select one failed comparison per
surviving guard there. All orders agreeing on those at most $2b$
positions are dead ends. At least $q!/(2b)!$ vertices are thereby
excluded from cycles, which suffices since $2b\le2b(b-1)$.

Otherwise take an irredundant subcover and always choose its first
enabled move in a fixed ordering. By Lemma~\ref{lem:guardcover}
this defines a function whose choice depends on at most
$r\le2(b-1)$ positions. For a given letter, membership in the
image of its selection region depends only on the relative order
on the transported positions: apply the inverse permutation to
test selection. Thus membership in the whole image depends on
at most $br$ positions. If a list is missed, at least
$q!/(2b(b-1))!$ lists are missed, and a cycle of the function
lies in its image.

If the function is onto, it is even by Lemma~\ref{lem:guardparity},
since $2r+8\le4b+4$. Again a shortest cycle has length at most
$q!/2$. Finally a unary nonuniversal automaton has $p=1$.
For $q\ge3$, equality $p=q!$ therefore requires $q\le4b+3$.
\end{proof}

\subsection{Three states over two letters}\label{sec:three}

The length of a cycle of rank lists can exceed the period of
its labels. We test short words directly and use the order graph
only to exclude longer minimal periods.

\begin{lem}[Reduction to strict tests]\label{lem:strictguards}
If $p>q!/2$, one can preserve $p$ without enlarging the alphabet
using only letters consisting of a weak permutation and the
strict tests of a strict partial order.
\end{lem}
\begin{proof}
Keep the letters used by a shortest rejected period. Its heights
are distinct, so each chosen matching is unmarked and each guard
holds at every occurrence of its letter. Mark all off-matching
edges and add marked edges for the transitive closure of the tests.
The closure is irreflexive because the tests hold at an occurrence.
The same ranks still certify rejection. Every accepting run on a
retained word survives, so no shorter rejected period is introduced.
\end{proof}

\begin{prop}[Binary maximum at three states]\label{prop:three}
For $q=3$ and $b=2$ under the hypotheses of
Theorem~\ref{thm:alphabet}, the maximum of $p$ is three.
\end{prop}
\begin{proof}
Use positions $0,1,2$ and move every token forward by one modulo
three on either letter. Test $x_0>x_1$ on $a$ and $x_1>x_0$ on $b$.
The rank lists
\[
 (2,1,3)\xrightarrow{a}(3,2,1)\xrightarrow{a}(1,3,2)
             \xrightarrow{b}(2,1,3)
\]
certify rejection. In a repeating word of length one or two,
a fixed occurrence visits all three rotations because the length
is coprime to three. Its tests on the tokens form a directed
triangle, impossible by Lemma~\ref{lem:compare}.

If $p>3$, Lemma~\ref{lem:strictguards} applies. Duplicate the
letter if only one remains. On three labelled positions there
are 19 strict partial orders: the empty relation, six single
comparisons, six forks and six total orders. Together with the six
permutations these give 114 letters. The following exhaustive
count uses unordered pairs with repetition. The first three rows
classify pairs by the first successful test group.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Test & Pairs\\
\midrule
$a$ or $b$ rejects on repetition & $3\,927$\\
$ab$ rejects on repetition & $312$\\
$aab$ or $abb$ rejects on repetition & $54$\\
No cycle on the six orders & $2\,262$\\
\midrule
Total & $6\,555$\\
\bottomrule
\end{tabular}
\end{center}
Here is the complete enumeration procedure.
\begin{enumerate}
\item Keep the transitive subsets of the six ordered pairs of
distinct positions. Pair each with every permutation and index
the resulting letters. For every $i\le j$ use letters $i,j$ as
$a,b$. Up to rotation and repetition, the five words in the table
cover all periods of length at most three.
\item For each word start with tokens $(0,1,2)$ and no arrows.
At each step record the comparisons as arrows on the current
tokens, then move them by the permutation. Repeat whole words
until the initial token list first returns. Close the arrows
transitively, allowing intermediate vertices $0,1,2$ in turn.
An empty diagonal is equivalent to rejection by
Lemma~\ref{lem:compare}, since exactly these tests recur.
For simultaneous tests the same proof applies: a trace can
follow a token to any chosen test and switch tokens there.
\item For every pair left over, form the order graph and repeatedly
delete vertices without outgoing edges to surviving vertices.
In all $2\,262$ cases no vertex survives. A directed cycle would
survive every deletion.
\end{enumerate}
The counts sum to $114\cdot115/2$. A larger minimum would fail
all five tests and require a cycle, which excludes every pair.
The accompanying \texttt{code/matching\_periods.py} also checks
each word by testing whether any marked edge in its layered graph
has a return path.
\end{proof}

\section{Recognizing a supplied period}\label{sec:words}

The preceding searches can revisit a graph. A different task
is to read a proposed period once, from left to right, and
accept it exactly if it is bad. We determine the state complexity
of this finite-word problem. For lower bounds we use the
fooling-set method (see also \cite{GS}), allowing one rejected
crossing per pair of distinct cuts. In particular, even nondeterminism
does not give a recognizer of size polynomial in $m$ times $F_m$.

\subsection{Comparison matrices}

Use the full alphabet of $m\times m$ matrices with entries
$0,1,2$ and let $\mathcal L_m$ be the language of nonempty
bad words. A \emph{comparison matrix} $G$ of size $p\times q$
is specified by two real lists $a_1,\ldots,a_p$ and
$b_1,\ldots,b_q$. Its entry at $(i,j)$ is $2$ for $a_i>b_j$,
$1$ for equality and $0$ for $a_i<b_j$. The sets of values
used by the lists may differ. Denote the number of distinct
such matrices by $C_{p,q}$ and put $C_m=C_{m,m}$.
Equivalently we are counting all realizable sign patterns
of the hyperplanes $a_i=b_j$, including points on the hyperplanes.

A square matrix $M$ is bad exactly when there is a list $a$
such that $M\le T(a,a)$ entrywise. Indeed the graph of $M$
must have no directed cycle containing a strict link. Use the
maximum number of strict links on a path starting at each
position as the list $a$. Conversely such a list supplies
decreasing ranks on every strict link. Here and below $T(a,b)$
uses the comparison rule of Section~\ref{sec:shape} for arbitrary
lists.

\begin{thm}[Exact state costs]\label{thm:word}
For $m\ge1$ the minimum numbers of states of nondeterministic
and complete deterministic finite automata for $\mathcal L_m$
are respectively
\[
                        C_m+1,\qquad 3^{m^2}+1 .
\]
\end{thm}
\begin{proof}
\emph{Nondeterministic upper bound.}
Comparison matrices are closed under right multiplication by
an arbitrary letter $M$. For $G=T(a,b)$ and output column $j$,
take the least $b_i$ with $M_{ij}\ne0$. Use that value as
the new column threshold unless a minimizing link is strict.
In that case take a threshold just below it, with no row value
equal to or between the new and old thresholds except possibly
at the old one. If the column is empty, take a threshold strictly
above all row values. Comparing $a$ with these thresholds
gives exactly $GM$.

From a new nonaccepting state, on the first input letter $M$
choose any $D=T(a,a)$ and enter $DM$. Continue by ordinary
right multiplication and accept precisely at bad matrices.
For a word of product $X$ this procedure finishes at $DX$.
Since $D$ contains the weak identity, $X\le DX$. Hence
acceptance implies badness of $X$. If $X$ is bad, choose its
rank certificate $D$. Then $DX\le DD=D$, giving acceptance.

\smallskip\noindent
\emph{Nondeterministic lower bound.}
For a comparison matrix $G$ put $G^\dagger_{ji}=2-G_{ij}$.
Realizations of $G$ and $G^\dagger$ use the same lists in
the opposite order. The word $G\,G^\dagger$ is bad by these
ranks. If $G_{ij}>H_{ij}$ then $G\,H^\dagger$ has a strict
diagonal at $i$. Thus for two different comparison matrices
at least one crossed word is rejected.

Let $W$ be the all-weak matrix. Replace the pair $(W,W)$ by
$(W,\epsilon)$ and $(\epsilon,W)$, where $\epsilon$ denotes
the empty word. They conflict with one another because the
empty word is rejected. For $G\ne W$, if $G$ is bad then $G$
has a zero entry, since any strict edge in a matrix of full
support lies on a cycle. Thus $W G^\dagger$ has a strict
diagonal. If $G$ is good then $G\epsilon$ is already rejected.
This proves the conflict with $(W,\epsilon)$. Apply the same
argument to $G^\dagger$ for $(\epsilon,W)$. The resulting
$C_m+1$ pairs form a fooling set. On an accepting run mark a
state at the cut of each pair. A repeated state would allow
both crossed words to be accepted by splicing the runs.

\smallskip\noindent
\emph{Deterministic cost.}
Store the product and use one fresh initial state. Any two
different products are distinguished by a one-link suffix.
If their entries at $(i,j)$ differ, use the link $j\to i$,
strict if the smaller entry is zero and weak otherwise.
The new product has just one possible nonempty column, so
the strict diagonal test is decisive. Every product occurs
as a letter. The empty prefix acts on nonempty continuations
like the identity and differs from it at the empty continuation.
Hence the extra state is necessary.
\end{proof}

\subsection{Counting the states}\label{sec:countcmp}

\begin{prop}\label{prop:countcmp}
The bivariate exponential generating function is
\[
 \mathcal G(x,y)=\sum_{p,q\ge0}C_{p,q}\frac{x^p y^q}{p!\,q!}
   =\frac{e^{x+y}}{1-(e^x-1)(e^y-1)(1+e^{x+y})}.
\]
Let $\lambda=0.434175\ldots$ be the unique positive solution of
$(e^\lambda-1)^2(1+e^{2\lambda})=1$. Then
\[
                    C_m=\Theta\left(
            \frac{(m!)^2}{\lambda^{2m}\sqrt m}\right).
\]
\end{prop}
\begin{proof}
List the levels of the joint order from low to high, merging
consecutive levels containing only rows, and likewise only
columns. The resulting list is unique. Identical rows form
a row class and identical columns form a column class. The
first are ordered by increasing entries and the second by
decreasing entries. Cross comparisons order the classes
relative to one another and identify mixed levels. Thus the
reduced list can be recovered from the matrix.

Put $X=e^x-1$, $Y=e^y-1$. Between mixed levels, the single-side
levels alternate. The series for such a possibly empty segment
is $A=(1+X)(1+Y)/(1-XY)$. A mixed level has weight $XY$.
The list therefore has series $A/(1-XYA)$, giving the formula.

For the estimate put $K(x,y)=(e^x-1)(e^y-1)(1+e^{x+y})$.
Expand $\mathcal G$ as $\sum_{k\ge0} e^{x+y}K(x,y)^k$.
The following probability calculation supplies both directions
of the diagonal estimate. Write $Z$ for a Poisson variable of
mean $\lambda$ conditioned to be positive, $V$ for an ordinary
Poisson variable of that mean, and $\xi$ for an independent
Bernoulli variable of parameter $e^{2\lambda}/(1+e^{2\lambda})$.
Use independent copies at successive steps. Define
\[
              S_k=V_0+\sum_{j=1}^k (Z_j+\xi_j V_j).
\]
Take $S'_k$ with independent Poisson variables but the same
Bernoulli choices. The probability generating function of the
two increments at a step is $K(\lambda x,\lambda y)$, since
$K(\lambda,\lambda)=1$. With
$p_k=\Pr(S_k=m\mid \xi_1,\ldots,\xi_k)$ and
$g_k=\mathbb E p_k$, coefficient extraction gives
\[
   \frac{\lambda^{2m} C_m}{(m!)^2}
       =e^{2\lambda}\sum_{k=0}^m\mathbb E p_k^2 .
\]

The sum of the $g_k$ is the probability of hitting $m$, since
the increments are positive integers. It tends to $1/\mu$,
where $\mu$ is their mean. Indeed the series for these hitting
probabilities is
\[
       \frac{\exp(\lambda(z-1))}{1-K(\lambda z,\lambda)} .
\]
The only pole on the closed unit disc is the simple pole at one,
because the increment distribution has positive mass at both
one and two. The principal part there is $1/(\mu(1-z))$.
Subtract it and use analyticity on a larger disc.

For a fixed sufficiently large $D$, a positive amount of the
hitting probability lies at $|k-m/\mu|\le D\sqrt m$. In fact a
hit earlier or later requires $S_k$ at the corresponding endpoint
to be respectively at least or at most $m$. The variance is
$O(m)$ there, so Chebyshev's inequality gives total outside mass
$O(D^{-2})$ for large $m$. By Cauchy--Schwarz on the window,
$\sum_k\mathbb E p_k^2\ge\sum_k g_k^2=\Omega(m^{-1/2})$.

For the upper bound the probability of an early hit with
$k<m/(2\mu)$ is $O(1/m)$ by the same argument. For larger $k$
we have $p_k=O(k^{-1/2})$ uniformly in the Bernoulli choices.
To see this, write the distribution of $Z$ as a mixture with
a fixed positive weight of the uniform law on $\{1,2\}$,
using the smaller of the two masses. Except with probability
$O(1/k)$, a linear number of the $k$ terms use this law, by
Chebyshev's inequality. Condition on the mixture choices and all
other summands. A translated fair binomial distribution has
maximum atom $O(k^{-1/2})$ by Stirling's formula. Hence the sum
of the remaining second moments is at most
$O(m^{-1/2})\sum_k g_k=O(m^{-1/2})$.
\end{proof}

\subsection{Binary alphabets}

\begin{lem}[Realizing comparisons]\label{lem:cmpcode}
For each $m$ there is a fixed pair of matrices on $m+10$
positions with the following property. Every $m\times m$
comparison matrix $G$ is realized by a nonempty binary word
$w_G$ of length $O(m^4)$. On a concatenation of any positive
number of such words, badness agrees with badness of the
corresponding product of comparison matrices.
\end{lem}
\begin{proof}
Use $m$ cells, two temporary cells $c,t$ and the five local
instructions idle, swap, erase the first identity link, add
a weak link from the first to the second cell, and add a
strict link in the same direction. Follow each by a one-cell
rotation. As in Lemma~\ref{lem:two} give just the first two
cells five copies each. This adds eight positions. We need
no checker since we use only words supplied by the encoding.
A step at arbitrary indices with zero net rotation requires
$O(m^2)$ binary symbols. Move the two positions next to one
another by adjacent swaps, rotate to the front, act, and
restore their locations. Each adjacent operation with restored
orientation costs one turn of the array.

It remains to realize $G=T(a,b)$ in $O(m^2)$ elementary steps.
Think of a cell as the column of routes from all original
inputs. Erasure clears a column. Adding a link copies the
originating column into its destination by taking the entrywise
maximum, with every nonzero copied entry made strict if the link
is strict. We need room for output columns as the input columns
are consumed.

List the distinct values of $a,b$ in increasing order. Give a
level weight equal to its number of inputs minus its number
of outputs. The weights sum to zero. Cut at a minimum of the
prefix sums and process the upper segment first, then the lower
segment, increasing within each. Every processed prefix in this
rotated order has nonnegative weight.

Clear $c,t$. Copy weakly to $c$ the union of all original
columns from the upper segment. At a level $v$ clear $t$ and
add to it all still unprocessed inputs of value $v$ weakly
and all those of larger value strictly. In the lower segment
also add $c$ strictly. Thus $t$ is exactly the required output
column for $v$. Erase all inputs of value $v$, and copy $t$
weakly into as many free cells as there are outputs of value
$v$. The prefix inequality guarantees space. Previously written
outputs do not enter these operations. At the end erase the
temporary cells and permute the outputs into order. This takes
$O(m^2)$ elementary operations, including initialization.

At a cut just after a code word only base copies of the data
can be on a periodic route. The dispatch letter returns to base
copies, and both temporary cells have been cleared. Between
these cuts the product on the data is precisely $G$. This
proves the asserted preservation.
\end{proof}

\begin{cor}\label{cor:binaryword}
Let $D_m$ be the maximum, over pairs of matrices on $m$
positions, of the minimum NFA size for recognizing their bad
nonempty words. For $m>10$,
\[
                     C_{m-10}\le D_m\le C_m+1 .
\]
In particular $\log D_m=2\log(m!)-2m\log\lambda+O(\log m)$.
\end{cor}
\begin{proof}
Use the pairs $(w_G,w_{G^\dagger})$ for all comparison matrices
of size $m-10$. By Lemma~\ref{lem:cmpcode} the same splicing
argument applies. Restrict the full-alphabet NFA for the upper
bound, then use Proposition~\ref{prop:countcmp}.
\end{proof}

Thus a one-pass nondeterministic recognizer needs leading
coefficient two in the logarithm of its state count, even
over a binary alphabet. The graph search has coefficient one
in its time exponent. These measures differ because the
recognizer must handle every word presented to it, including
the polynomial-length words in the preceding lower bound.

\subsection{Even total backwards functions require many states}

The $2^m$ search of Section~\ref{sec:subset} also has no
counterpart of the same size for reading individual periods.
A small construction gives a larger lower bound even than
storing two independent subsets.

\begin{prop}\label{prop:nfa}
Over all total backwards maps with weak and strict tags, any
NFA recognizing the nonempty bad words needs at least
$72^{\lfloor m/3\rfloor}$ states. Correctness on words of
length two suffices. For some pair of total letters the bound
is $72^{m/3-O(1)}$.
\end{prop}
\begin{proof}
Use backwards reading order. We first give eight pairs of
partial functions on $\{1,2\}$. In the table $0$ means undefined,
and a string gives the two successive images. Entry $ij$ of
the right-hand matrix is one when applying $a_i$ then $b_j$
has no periodic point. It is enough to check that the square
of this partial composite is everywhere undefined.
\[
\begin{array}{c|cc}
i&a_i&b_i\\\hline
1&01&11\\2&02&21\\3&12&01\\4&11&02\\
5&10&22\\6&20&12\\7&21&10\\8&22&20
\end{array}
\qquad
\begin{pmatrix}
1&0&1&1&0&1&1&0\\
1&1&1&0&0&0&1&1\\
0&0&1&0&0&0&0&1\\
0&0&1&1&0&0&0&0\\
0&1&1&1&1&0&0&1\\
0&0&0&1&1&1&1&1\\
0&0&0&1&0&0&1&0\\
0&0&0&0&0&0&1&1
\end{pmatrix}.
\]
The diagonal entries are one and no two opposite off-diagonal
entries are both one.

On three positions choose a distinguished source $x$ and
an intermediate position $y$ in $3^2$ ways. The first map sends
$x$ weakly to $y$, and the second sends $y$ weakly back to $x$.
Order the other two positions on each side by their indices.
There apply $a_i$ and $b_i$ respectively, making every link
strict and sending undefined values to the distinguished target
on the other side. With matching choices of $x,y$, any
trajectory entering the distinguished pair stays there.
The table now says exactly which combinations are bad.
With different choices of $(x,y)$, no entirely weak cycle is
possible, since each map has just one weak link. Totality
guarantees a periodic orbit. Thus the $72$ pairs form a
fooling set.

Use independent triples and pad by weak fixed points.
Badness requires badness on every triple. Distinct tuples
differ on a triple which excludes at least one of the two
crossings. For forward reading simply reverse each pair,
interchanging the two crossings.

Finally, rotate whole triples, selecting an arbitrary total
tagged function on the first triple before each rotation.
One full turn implements any desired tuple of functions.
The decoded alphabet has constant size $6^3$. Use the copies
of Lemma~\ref{lem:two} on the first triple, with no checkers
or delimiter guard since only chosen encodings are tested.
This uses $3(6^3-1)$ extra positions, independent of the number
of triples. Every encoded function returns to base copies, so
the same argument applies at the cuts of the encoded pairs.
\end{proof}

Since $72^{1/3}>4$, this separation already holds over a
binary alphabet of total backwards functions. It is a lower
bound on states for testing a word supplied in sequence.
It does not raise the conditional time lower bound for
searching a graph.

\subsection{How many incompatible choices can one encode?}

Suppose that each choice of a symbol is implemented by a
nonempty word on $m$ positions at a common control. Repeating
just one choice must give a bad period, while mixing two choices
must expose progress. This is the property used by the assignment
blocks in the first reduction of Theorem~\ref{thm:seth}.

\begin{prop}\label{prop:mix}
Let $w_1,\ldots,w_s$ be bad closed words at the same vertex.
Suppose $w_i^a w_j^b$ is good for every $i\ne j$ and all
positive $a,b$. The exact maximum of $s$ is $P(m)$ for
fan-in free links and $F_m$ for unrestricted links.
\end{prop}
\begin{proof}
In the first case replace each word by an idempotent power.
Its partial backwards map retracts onto its image, weakly
on the image. If two such retractions admitted a common order
as in Lemma~\ref{lem:pack}, their product would be bad. This
uses no minimality hypothesis. The disjoint order sets have
mass at least $1/P(m)$ each. Conversely partition the positions
into blocks of optimal sizes. Each symbol chooses one position
in each block and sends the whole block there, weakly exactly
at the chosen position. Mixing two different choices forces
a strict circular trace on some block, also after powering.

In the general case assign to the product of each bad word a
rank certificate as in Section~\ref{sec:words}. Two words with
the same total preorder would have a bad product since all
their links respect that order. Conversely use one matrix
$T(a,a)$ per total preorder. Each is idempotent and bad.
At a comparison where two orders differ there are opposite
links of which at least one is strict. The product therefore
has a strict diagonal.
\end{proof}

This bound is about the indicated encoding requirement.
A reduction which can rule out just one of two crossed
concatenations, as in Proposition~\ref{prop:nfa}, has more
freedom.

\section{Computations and reproducible examples}\label{sec:exp}

\subsection{Comparing independent decisions}

The implementations use explicit matrices. A direct reference
solver saturates typed products and tests the diagonal condition
on idempotents. The profile solver constructs the reachable
ordered graph and applies Theorem~\ref{thm:peel}. We compared
their answers and checked each period returned by the latter on
the original graph. The one-control tests below take unordered
pairs of matrices, allowing repetition. A strict-only matrix
has entries in $\{0,2\}$.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Domain & Inputs & Satisfy $\SC$ & Fail $\SC$\\
\midrule
All matrices, $m=2$ & 3\,321 & 1\,597 & 1\,724\\
Fan-in free, $m=3$ & 58\,996 & 13\,728 & 45\,268\\
Strict-only, $m=3$ & 131\,328 & 111\,448 & 19\,880\\
Seeded graphs of varying width & 10\,000 & 4\,773 & 5\,227\\
\bottomrule
\end{tabular}
\end{center}

There were no disagreements in these $203\,645$ comparisons.
For instance there are $(1+2\cdot3)^3=343$ fan-in free
matrices at width three, giving $343\cdot344/2$ pairs.
The collections overlap. For transition-B\"uchi automata we
also tried all four initial sets for each width-two pair.
Of $13\,284$ inputs, $4\,037$ were universal. Each returned
lasso was checked by a separate reachability test on the product
of the states with the cyclic positions of its period.

\subsection{Size of the reachable profile graph}

We reconstructed three synthetic families from the descriptions
in \cite[pp.~46:26--46:27]{CJPR}. We give their precise definitions
so the counts can be reproduced without the original benchmark
files. In A the root has a weak edge to each of $N-1$ leaves and
every return is strict, all at width one. In C the returns of
even-numbered leaves are weak, numbering leaves from one.
B has one vertex and a single permutation letter, the cycle
$1\to2\to\cdots\to m\to1$ with only the final link strict.

\begin{center}\small
\begin{tabular}{@{}lrrrl@{}}
\toprule
Family & $(N,m)$ & Profiles & Lifted edges & Result\\
\midrule
A & $(10\,000,1)$ & $10\,000$ & $19\,998$ & satisfies $\SC$\\
B & $(1,600)$ & $1\,199$ & $1\,199$ & satisfies $\SC$\\
C & $(10\,000,1)$ & $10\,000$ & $19\,998$ & length two\\
\bottomrule
\end{tabular}
\end{center}

For A and C the lift simply copies the graph. For B there are
exactly $2m-1$ reachable profiles. Each of the first $m-1$
steps separates one more position by its unique strict visit.
The discrete order then rotates with period $m$. This explains
why the worst-case count $F_m$ is a poor predictor of the size
of this particular instance. The table concerns state counts
from these reconstructions. The accompanying timings are local
measurements and do not compare implementations.

\subsection{Tests of the lower-bound constructions}

The switch tests enumerate pairs of positive matrices with the
chosen balanced margins for $1\le h\le s\le5$. The streaming
successor test agreed with explicit lexicographic enumeration
on $221\,748$ pairs. For $698$ consecutive pairs, including the
wraps, multiplication of the individual buffer operations gave
exactly $T(A(C),A(C'))$ and erased every buffer path.
For $s=3,h=2$ the balanced margins are $(5,4)$. Each of the
three lists contributes $9!/2^3=45\,360$ arrangements.
A separate simulation visited $136\,080$ distinct arrangements
in one return, making three switches and one matrix wrap.
This example uses a fixed $h$ to test switches, irrespective
of which $h$ maximizes $c_{3,h}$.

For Corollary~\ref{cor:eleven} the program \texttt{palindrome.cpp}
exports all sixty matrices. It traversed the $46\,569\,600$
arrangements, comparing the pivot tests with the library
permutation successor and checking the inequalities of every
selected matrix. Four lists contributed $9\,979\,200$ steps
each, the remaining list $6\,652\,800$. The exclusion of
shorter words uses Theorem~\ref{thm:blocks}.

The ternary construction has a separate end-to-end binary
implementation. It uses a frame with one header for the digit
action and parallel old and new bits of the sweep index.
The header also determines whether a carry was present.
For $k=1,3,5,7$ trits the program multiplied the two actual
tagged maps along the encoded counter periods of lengths
$21$, $1\,623$, $26\,004$ and $343\,362$ respectively, finding
no strict cycle. These are lengths of the exhibited encodings.
For $k=1,3$, all $1\,644$ single binary flips and all $990$
substitutions of a different header or data symbol of the same
type created a strict cycle. A direct decoder agreed with the
functional graph test on these mutations.

Other small tests include $67\,680$ digit writes, $2\,632$ table
products and $8\,400$ lassos for the common accepting state with
a specified finite forbidden factor. These checks cover separate
parts of the construction. The register-to-binary compilation
and the asymptotic bounds are justified by the proofs in
Sections~\ref{sec:binary}--\ref{sec:buchi}.

For the comparison states in Theorem~\ref{thm:word} we obtain
$C_1=3$, $C_2=51$, $C_3=2\,067$ and $C_4=155\,187$.
The program \texttt{word\_states.py} checks the first three
counts independently by enumerating joint weak orders. At widths
one and two it also checks all pairs in the fooling set and
closure under every possible letter. We multiplied the actual
binary encodings in Lemma~\ref{lem:cmpcode} for $183$ joint
lists of widths one through five. All gave the prescribed
comparison matrices at the designated cuts.
For Proposition~\ref{prop:nfa}, testing all $72^2$ concatenations
gave $252$ bad words, with every diagonal and at most one
member of each crossed pair.

\subsection{Exact spectra for two letters}

We now use one control with two ordered letters. At a fixed
width $m$, each letter is either a total function on $[m]$ tagged
independently at every position, or a partial function with no tag
on an undefined position. These spaces have $(2m)^{2m}$ and
$(2m+1)^{2m}$ labelled pairs respectively. The partial space includes
the total one. Entries in the last column count labelled pairs
attaining the maximum finite shortest period. The column headed
$\SC$ counts pairs having no bad period.

\begin{center}\small
\begin{tabular}{@{}llrrrr@{}}
\toprule
$m$ & Maps & Pairs & $\SC$ & Maximum & At maximum\\
\midrule
4 & Total & 16\,777\,216 & 8\,089\,912 & 10 & 48\\
4 & Partial & 43\,046\,721 & 11\,291\,160 & 10 & 48\\
5 & Total & 10\,000\,000\,000 & 5\,161\,813\,720 & 17 & 480\\
5 & Partial & 25\,937\,424\,601 & 7\,345\,673\,585 & 17 & 480\\
6 & Total & 8\,916\,100\,448\,256 & 4\,834\,174\,356\,864 & 32 & 2\,880\\
6 & Partial & 23\,298\,085\,122\,481 & 6\,939\,830\,046\,204 & 32 & 2\,880\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Orbit and tag reduction.}
The program \texttt{periods.cpp} first takes representatives for
the first untagged map under conjugation by permutations of the
positions. For a fixed representative it enumerates the orbits of
the second map under the stabilizer of the first. A representative
pair contributes the index of its common stabilizer to each labelled
count. For instance the partial width-six run used $19\,649\,528$
orbits of untagged ordered pairs. Tags are then handled on the
chosen representative without any further symmetry factor.
Every position with a defined map value has a bit indicating weakness.

For a fixed mask $M$ of weak positions, breadth-first search uses
states $(f,S)$ where $f$ is the current transformation and $S$ the
starts with a defined entirely weak route. On appending a letter $g$
with weak domain $W$, update to $(g\circ f,S\cap f^{-1}(W))$.
Test each newly formed nonempty word before identifying repeated
states. It is bad exactly when the cyclic points of the composite
are contained in the second coordinate. The cyclic points are the
image of the $m$th power after deleting undefined values.
This proves minimality of a returned period. When the search reaches
a prescribed queue index, the test of Theorem~\ref{thm:escape}
can terminate the search if it certifies that no period exists.

If a shortest bad word uses the set $R$ of letter-position pairs on
its periodic trajectories, then every mask $M'$ with
$R\subseteq M'\subseteq M$ has the same shortest length. The word
still works, and any shorter word at $M'$ would work at $M$.
If there is no bad word at $M$, no submask admits one. This justifies
filling whole intervals of masks from one search. The logs include
the orbit totals, mask-weight checks, the histogram with zero
denoting success of $\SC$, and representatives for all positive
lengths found.

\begin{ex}[Length 32]
Number positions from zero. In backwards reading order take
\[
 f_a=(4,3,2,1,0,0),\qquad f_b=(4,2,3,5,1,0).
\]
The weakness mask is $1973$ with bit $j$ for $a$ at $j$ and
bit $6+j$ for $b$ at $j$, the least significant bit numbered
zero. A shortest bad word is
\[
        \texttt{aabbabbaabbbbaabbabbaabbbbaabbbb}.
\]
The separate script \texttt{witness.py} uses a direct product
search on the displayed example without orbit or interval
reduction. It verifies both the word and the absence of a shorter
bad period.
\end{ex}

\clearpage
\section{Open questions}

\paragraph{Open Question 1 (Fan-in free graphs).}
Can a deterministic algorithm decide $\SC$ on fan-in free trace
graphs of width $m$ in $O^*(3^{m/3})$ time?

Theorem~\ref{thm:main} gives $O^*(2^m)$ time and rules out any
smaller base than $3^{1/3}$ under SETH. The packing argument
counts subsets in successful components at the least successful
rank. Can we also bound the number of representatives examined
at earlier ranks and on inputs with no successful component?
Propositions~\ref{prop:nfa} and~\ref{prop:mix} constrain two
approaches to closing the gap, finite-word recognition and
reductions that reject every mixed choice.

\paragraph{Open Question 2 (Binary periods).}
Is there a constant $c>0$ such that $B_m\ge F_m/m^c$ for all
sufficiently large $m$? Does the same bound hold for $P_m$
in the binary B\"uchi model of Theorem~\ref{thm:overview}?

The logarithmic gap is $O(\sqrt m\log m)$ in both models.
A polynomial loss would reduce it to $O(\log m)$. Even with
constant control overhead, the current counter needs space for
a full row and for the remaining column totals.

\paragraph{Open Question 3 (Decision versus search).}
For unrestricted trace graphs, can a deterministic algorithm
decide $\SC$ in $O^*(F_m/2^{\delta m})$ time for some fixed
$\delta>0$?

Such a saving preserves the leading coefficient of $m\log_2 m$
in the exponent, so the SETH bound in Theorem~\ref{thm:main}
leaves it possible. By Theorem~\ref{thm:overview}, writing out
even a shortest bad period can already exceed this time on
one vertex with two matrices.

\paragraph{Open Question 4 (Binary state complexity).}
Is $D_m=\Theta(C_m)$ for one-pass nondeterministic recognition
of bad nonempty words over two matrices?

Corollary~\ref{cor:binaryword} gives $C_{m-10}\le D_m\le C_m+1$
for $m>10$. The ten auxiliary positions in
Lemma~\ref{lem:cmpcode} leave a polynomial gap. How much of
this loss is inherent in restricting the alphabet to two letters?

\paragraph{Open Question 5 (Alphabet size for the exact factorial).}
Let $b_{\min}(q)$ be the least alphabet size for a nonuniversal
$q$-state transition-B\"uchi automaton with all states initial,
a perfect matching in each letter and $p(\mathcal A)=q!$.
Is $b_{\min}(q)=O(q)$?

For $q\ge3$, Theorems~\ref{thm:matching} and~\ref{thm:alphabet} give
\[
  \left\lceil\frac{q-3}{4}\right\rceil
       \le b_{\min}(q)\le \binom q2+1.
\]
The upper bound uses a separate letter for each pivot and
exchange partner in lexicographic enumeration. Can a different ordering of the permutations reuse the same
move for many such pairs?

\clearpage
\phantomsection

\end{document}